\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,textwidth=159mm,textheight=239mm,headheight=15pt,headsep=6mm,footskip=11mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage{tikz,fancyhdr}
\usepackage{xcolor}
\definecolor{ink}{HTML}{142F46}
\definecolor{sea}{HTML}{00605E}
\usepackage[unicode,colorlinks=true,citecolor=sea,linkcolor=sea,urlcolor=sea,
pdfauthor={Idriss Olivier Bado},
pdftitle={The critical triangle condition for nearest-neighbour bond percolation in nine dimensions}]{hyperref}
\usepackage{bookmark}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\ind}{\mathbf 1}
\newcommand{\dd}{\mathrm d}
\newcommand{\Gint}{\mathcal G}
\newcommand{\Hint}{\mathcal H}
\newcommand{\TV}{\mathbb T^9}
\allowdisplaybreaks[1]
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink} The critical triangle condition for\\[4pt]
nearest-neighbour bond percolation\\[4pt] in nine dimensions\par}
\vspace{13pt}
{\large Idriss Olivier Bado}\\[3pt]
{\small Aix-Marseille University, Marseille, France}
\end{center}
\begin{abstract}
We study independent nearest-neighbour bond percolation on
$\mathbb Z^9$. We prove that the triangle diagram at criticality
is less than $1.4$ and obtain the bounds $0.05925<p_c<0.05960$.
The proof follows the reciprocal susceptibility and the Fourier
transform of the two-point function divided by the susceptibility.
A detour around a pivotal bond carries two marked vertices.
Their displacement gives a shifted triangle diagram that controls
the evolution of each Fourier mode of height at least $3/4$.
A time-weighted eighth moment bounds the contribution of earlier
values of the mode. In turn, the shrinking volume of the large
modes controls this moment up to criticality. We derive the initial
bounds from a three-state walk comparison, elementary cycle counts
and a one-dimensional integral estimate for return probabilities.
\end{abstract}

\section{Introduction}\label{sec:intro}

In independent bond percolation on $\Z^9$, each pair of vertices at
Euclidean distance one is joined by an open edge with probability $p$,
independently of the other pairs. Let $C(x)$ be the open cluster of
$x$, write $x\leftrightarrow z$ for the event that $z\in C(x)$ and set
\[
 \tau_p(x)=\PP_p(0\leftrightarrow x),\qquad
 \chi(p)=\E_p|C(0)|,\qquad
 p_c=\inf\{p:\PP_p(|C(0)|=\infty)>0\}.
\]
The triangle diagram is the convolution
\begin{equation}\label{eq:triangle}
 D(p)=\sum_{x,z\in\Z^9}\tau_p(x)\tau_p(z-x)\tau_p(z).
\end{equation}
Its finiteness at $p_c$ is the triangle condition of Aizenman and
Newman~\cite{AN}. We use the time scale $p=1-e^{-t/18}$, on which
each edge opens at rate $1/18$, and put
\[
 R=-\frac{\dd}{\dd t}\frac{1}{\chi(p)}
   =\frac{(1-p)\chi'(p)}{18\chi(p)^2},\qquad p_0=\frac1{17}.
\]
\begin{theorem}\label{thm:main}
For nearest-neighbour bond percolation on $\Z^9$,
\[
 D(p_c)<1.4.
\]
Moreover, $p_0<p_c$ and $R>0.753$ for all $p_0\le p<p_c$.
\end{theorem}

\noindent A consequence of Theorem~\ref{thm:main} and the results of Aizenman
and Newman~\cite{AN} and Barsky and Aizenman~\cite{BA} is the following
collection of mean-field estimates. See also Hutchcroft~\cite{Hutch}.
\begin{corollary}\label{cor:mf}
On $\Z^9$ one has
\begin{align*}
 \chi(p)&\asymp (p_c-p)^{-1} &&(p\uparrow p_c),\\
 \PP_{p_c}(|C(0)|\ge n)&\asymp n^{-1/2} &&(n\ge1),\\
 \PP_p(|C(0)|=\infty)&\asymp p-p_c &&(p\downarrow p_c).
\end{align*}
Here $\asymp$ denotes bounds from above and below by positive
constant multiples in the indicated range.
\end{corollary}

Combining the lower bound on $R$ with an upper bound obtained from
square detours also locates the transition.

\begin{corollary}\label{cor:pc}
The nearest-neighbour bond threshold on $\Z^9$ satisfies
\[
 0.05925<p_c<0.05960.
\]
\end{corollary}
\begin{proof}
By Corollary~\ref{cor:mf}, $1/\chi(p)$ tends to zero as $p\uparrow p_c$.
Theorem~\ref{thm:main} and the constant test in Lemma~\ref{lem:upper},
which applies up to criticality by Section~\ref{sec:main}, give
\[
 \frac{18\cdot0.753}{1-p_0}(p_c-p_0)
 \le\frac{1}{\chi(p_0)}
 =\int_{p_0}^{p_c}\frac{18R(u)}{1-u}\,\dd u
 \le18\cdot0.9904\,\frac{p_c-p_0}{(1+p_0)(1+p_c)} .
\]
Use $90\le\chi(p_0)<145$ from \eqref{eq:data} and solve
the two inequalities to obtain
\[
 p_0+\frac{(1+p_0)^2}{18\cdot0.9904\cdot145-(1+p_0)}
 <p_c\le p_0+\frac{1-p_0}{18\cdot0.753\cdot90}.
 \qedhere
\]
\end{proof}

\subsection{Context and method}

One way to understand the role of the dimension is to write the
triangle as the integral of the cube of the Fourier transform of
$\tau_p$ for $p<p_c$. A uniform upper bound of order $|k|^{-2}$
near the origin would lead to the radial integral
$\int_0^1 r^{d-7}\,\dd r$, finite precisely for $d>6$.
We will instead control the growth of the triangle by integrating
in the percolation parameter.

Hara and Slade~\cite{HS} proved the triangle condition for
nearest-neighbour percolation in sufficiently high dimensions and for
sufficiently spread-out percolation in each dimension above six. For the
spread-out model, Duminil-Copin and Panis~\cite{DP} gave a different
approach to mean-field behaviour. In the nearest-neighbour model the
degree is fixed by the dimension. Fitzner and van der Hofstad~\cite{FH}
proved the infrared bound in dimensions $d\ge11$ using the
nonbacktracking lace expansion.

Qiu's preprint~\cite[Theorem~7.1]{Qiu} gives a computer-assisted
argument for the triangle condition in dimensions nine and ten.
The author learned of its nine-dimensional result only after completing the present manuscript.
For $d=9$, Qiu obtains $D(p_c)\le1.39525$ and $p_c\le0.0599852$
by controlling $\tau_p^{*3}(e_1)$ on a subcritical interval.
Qiu's bound on $D(p_c)$ is sharper than ours, while
Corollary~\ref{cor:pc} gives a smaller upper bound on $p_c$.

Two further preprints cover dimension nine. Chen and Zhong~\cite{CZ}
propose a computer-assisted proof for all $d>6$, with an upper bound
of $1.374$ for $D(p_c)$ in dimension nine. Bai and
Peres~\cite[Theorem~1.1]{BP} obtain two-sided estimates of order
$(1+\|x\|_\infty)^{2-d}$ for $\tau_{p_c}(x)$ in dimensions seven
through ten. These estimates imply the triangle condition.

Our aim is to give an analytic proof in dimension nine with all
numerical estimates derived in the text. We build on Graham's
argument in dimension ten~\cite{Graham}. We use his cluster merger
inequality, the decomposition at a joining bond and the choice of
the nonbacktracking parameter as a starting point. We derive the
estimates with the constants needed here.

The main difficulty is that a bound on the \emph{total} error in the
joining-bond decomposition gives poor information near frequency zero.
At zero the normalized transform is identically one. To measure its
departure from one we need a bound that vanishes with the frequency.
We keep the position of two vertices on a detour around the joining
bond. One records where the connection to the first target branches off.
The other records the vertex whose removal destroys a connection to the
second target in an independent configuration. The displacement between
these vertices produces a factor $1-\cos(k\cdot x)$ in a triangle
diagram.

There are two reasons to concentrate on modes of height at least
$3/4$. First, the joining identity prevents a mode from crossing this
level upwards while $R$ has the lower bound in the continuation argument. Second, for a
sufficiently high moment the contribution below that level is absorbed
by the normalization. Only the volume occupied by the large modes
remains to be estimated.

There is a potential circularity. A bound on the
large modes controls an eighth moment, but estimating the motion of a
large mode itself requires information on that moment. We separate
two contributions. The part proportional to the frequency displacement
uses the full time integral. The part proportional to the height
deficit uses an exponentially weighted integral. Applying the
differential inequality at a maximum of the weighted deficit provides
exactly the required weight on earlier times.

Section~\ref{sec:main} first gives the entire
continuation argument. Sections~\ref{sec:rate}--\ref{sec:cap} prove
its differential and integral estimates. The initial data are derived
in Sections~\ref{sec:returns}--\ref{sec:start}. All finite decimals used
in inequalities denote exact rational numbers.

\section{Proof of the main theorem}\label{sec:main}

\subsection{Time, normalization and the diagrams}

Write $t_0=-18\log(1-p_0)$ and $t_c=-18\log(1-p_c)$. On $t<t_c$
the susceptibility is finite by sharpness~\cite{DT}. We suppress $p$
where the parameter is clear, writing
\[
 y=\chi(p)=\sum_x\tau(x),\quad y_0=\chi(p_0),\quad
 v=\log(y/y_0),\qquad \dot y=Ry^2,\quad \dot v=Ry .
\]
A dot always denotes differentiation in $t$. Let $J$ be the uniform
probability measure on the eighteen neighbours of zero. We use spatial
convolution $*$ and Fourier transform
$\widehat f(k)=\sum_x f(x)e^{ik\cdot x}$ on
$\TV=(\mathbb R/2\pi\mathbb Z)^9$. All unqualified frequency integrals
use Haar probability measure. Put
\[
 \lambda(k)=\widehat J(k)=\tfrac19\sum_{i=1}^9\cos k_i,\quad
 \sigma(k)=1-\lambda(k),\quad
 T(k)=\widehat\tau(k),\quad h(v,k)=T(k)/y.
\]
The connectivity matrix restricted to a finite set is the sum of the
outer products of the indicators of its cluster classes. Taking
expectations gives positive definiteness of $\tau$, hence $T\ge0$.
Thus $0\le h\le1$. Equality $h=1$ for $p>0$ requires $k=0$ on the
torus, since every unit vector has strictly positive mass.

We use the diagrams and scaled moments
\begin{align}
 I_j&=\int T^j,\qquad D=I_3,\qquad S=\int\lambda T^4,
 &\Gamma&=\int\lambda^2 T^4, \label{eq:diagrams}\\
 H_j&=y^3\int h^j=y^{3-j}I_j,
 &G_j&=y^3\int\lambda^2 h^j .\label{eq:normal}
\end{align}
In particular $\Gamma=(J^{*2}*\tau^{*4})(0)$ and
\begin{equation}\label{eq:change}
 G_4\,\dd v=R\Gamma\,\dd t.
\end{equation}
Any integral $\int\lambda^i T^j$ with nonnegative integer exponents
is nonnegative by spatial convolution, including when $i$ is odd.

\paragraph{Differentiation.}
For an increasing event on a finite set of edges, differentiation of
the product measure gives $1/18$ times the sum over edges of the
probabilities that the edge is closed and pivotal. For connection from
$0$ to $x$ orient a pivotal edge $(a,b)$ from the endpoint reached from
zero with the edge absent. The van den Berg--Kesten inequality
(BK)~\cite{BK} bounds the resulting summand, including its rate, by
$\tau(a)J(b-a)\tau(x-b)$. Evaluated at the upper endpoint of a compact
subcritical interval, this bound sums over $a,b,x$ to $y^2$ there.
Couple all edge states by independent uniform labels. For any fixed
edge and target, the clusters of the relevant sites at the upper
endpoint are almost surely finite. They determine the events in the
interval once the box contains those clusters and their neighbours.
At a fixed time almost surely none of the labels is at threshold.
Dominated convergence in the integrated finite-box identity, and
again for continuity of its integrand, gives continuous
$\ell^1$ differentiability and
\begin{equation}\label{eq:russo}
 0\le\dot\tau\le J*\tau^{*2}\quad\text{in space}.
\end{equation}
The nearest-neighbour pivotal event when zero is isolated shows that
$R>0$. This justifies the change of variable in \eqref{eq:change}
and all differentiations below. The extension of BK to connections
with finite path witnesses follows by increasing finite boxes.

\subsection{The continuation argument}

Propositions~\ref{prop:walk} and~\ref{prop:start} show that
$p_0<p_c$ and give the initial bounds
\begin{equation}\label{eq:data}
\begin{aligned}
 90&\le y_0<145, & R(t_0)&\ge0.780,\\
 D(p_0)&<1.351, & \Gamma(p_0)&<0.487,\\
 h(0,k)&\le (1+93.5\,\sigma(k))^{-1}.&&
\end{aligned}
\end{equation}
Write
\[
 \Gint(t)=\int_{t_0}^t\Gamma(u)\,\dd u,\qquad
 \Hint_\delta(v)=\int_0^v e^{-\delta(v-w)} H_8(w)\,\dd w .
\]
The integral $\Hint_0$ controls the terms in the shifted triangle
that are proportional to $\sigma$. The remaining term contains the
past values of $1-h$ at the frequency of interest. We will see why
a positive $\delta$ suffices for this term.

Fix a compact subcritical interval $[t_0,t_1]$ and suppose throughout it
that
\begin{equation}\label{eq:stop}
\begin{aligned}
 R&\ge b=0.751,& p&\le0.060,& D&\le1.4,\\
 \Gint(t)&\le0.0112,&
 \Hint_0(v)&\le0.000080,&
 \Hint_{0.53}(v)&\le0.000035 .
\end{aligned}
\end{equation}
All six inequalities are strict at the initial point. We show that
they improve strictly on the entire interval. In particular, we impose
no further assumption on the shape of $h$.

Integrating $\dd(1/y)/\dd t=-R$ gives, for $t_0\le u\le t\le t_1$,
\begin{equation}\label{eq:time}
 t-u\le\frac{1}{b\,y(u)},\qquad
 t-t_0<0.0148,\qquad
 p\le p_0+\frac{1-p_0}{18}(t-t_0)<0.0596 .
\end{equation}
We use
\[
 \alpha=\frac{1-p}{(1+p)^2},\qquad q=(1+p)^2,\qquad
 c=\frac{2p}{(1-p)^2}.
\]
Thus $\alpha\le68/81$, $q\le\bar q:=1.124$. The estimate on square detours
in Lemma~\ref{lem:upper} gives $R/\alpha\le0.9904$.

\subsection{Propagation at a single frequency}

Fix a frequency $k\ne0$. Write $d(v)=1-h(v,k)$ and introduce
\[
 d_\delta(v)=\max_{0\le w\le v}e^{\delta(v-w)}d(w),
 \qquad \delta=0.53 .
\]
This choice ensures $d(w)\le e^{-\delta(v-w)}d_\delta(v)$ at all
earlier times. At a time when $e^{-\delta v}d(v)$ attains its
maximum so far, $d_\delta(v)$ equals $d(v)$.

Put $M_3(k)=\sum_x(1-\cos(k\cdot x))\tau(x)\tau^{*2}(x)$.
By Lemma~\ref{lem:loss}, whenever $h=3/4$,
\[
 \partial_v h\le \frac{68/81}{0.751}\left(1+\frac9{16}\right)
                  -\frac74<0 .
\]
Consequently if $h(v,k)\ge3/4$, the same holds throughout $[0,v]$.
In that case \eqref{eq:data} gives
\begin{equation}\label{eq:dinit}
 d(0)\ge93.5\,\sigma(k) h(0,k)\ge70\,\sigma(k)>0.
\end{equation}
The estimates of Lemmas~\ref{lem:loss} and~\ref{lem:shift} are
\begin{equation}\label{eq:use}
\begin{aligned}
 \frac R\alpha(\partial_v d+d)
 &\ge (1-B)(1-h^2)+h^2\big[(1+c-\bar q D/3)\sigma-\bar q M_3(k)\big],\\
 B&\le0.08696+3\bar q(16/17)\Gint(t)<0.1226,\\
 M_3(k)&\le0.80\,\sigma(k)+0.022\,d_\delta(v).
\end{aligned}
\end{equation}
The last estimate depends on the past of this mode. We first use it
only at a time when $d(v)=d_\delta(v)$. Then $\sigma\le d(v)/70$ by
\eqref{eq:dinit}. Since $1+c-\bar q (D/3+0.80)>-0.30$ by \eqref{eq:stop},
division by $d(v)>0$ gives
\[
 \frac R\alpha\frac{\partial_v d+d}{d}\ge
 (1-0.1226)(1+h)
 -h^2(1.124\cdot0.022+0.30/70).
\]
Subtract $0.9904(1+0.71h)$ from the right-hand side. The difference is
concave in $h$, with values exceeding $0.001$ and $0.031$ at
$3/4$ and $1$, respectively. The upper bound on $R/\alpha$ implies
\begin{equation}\label{eq:logistic}
 \partial_v d>0.71\,h\,d>0.53\,d\qquad
 \text{if }h\ge3/4\text{ and }d=d_\delta .
\end{equation}

Consider $g(w)=e^{-\delta w}d(w)$ on $[0,v]$. At zero the maximum
condition is automatic, so $g'(0)>0$. At a first zero of $g'$ the
function would still attain its running maximum, and
\eqref{eq:logistic} would give $g'>0$ there. By continuity of $g'$
this proves that $g$ is increasing on the entire interval. In
particular \eqref{eq:logistic} holds throughout. The argument is for
one fixed frequency and avoids choosing a first exceptional mode
over a continuum of frequencies.

Integrating $\partial_v\log(d/h)=(\partial_v d)/(dh)>0.71$ and
using \eqref{eq:dinit} gives the desired bound, also true at $k=0$
by equality,
\begin{equation}\label{eq:shape}
 \boxed{\quad h(v,k)\ge3/4\quad\Longrightarrow\quad
 h(v,k)\le\frac1{1+93.5\,e^{0.71v}\sigma(k)}.\quad}
\end{equation}

\subsection{Continuation to the critical point}

The exponent $0.71$ exceeds $2/3$. In nine dimensions the integral of the twenty-fifth power of the right-hand
side of \eqref{eq:shape}, multiplied by $y^3$, decays at least as
fast as $\exp((3-9\cdot0.71/2)v)$. Lemma~\ref{lem:cap} combines
this with a differential inequality below height $3/4$ to give
\begin{equation}\label{eq:improve}
 \Hint_0(v)<0.000080,\qquad \Hint_{0.53}(v)<0.000035,\qquad \int_0^v G_4(w)\,\dd w<0.0084 .
\end{equation}
By \eqref{eq:change}, $\Gint(t)<0.0084/0.751<0.0112$.
Lemma~\ref{lem:merger} shows that $R+2.42\Gint$ is nondecreasing.
In particular $R$ is continuous and of bounded variation on the
interval. Multiplying the measure inequality
$\dd R\ge-2.42\,\Gamma\,\dd t$ by $2R>0$ and applying the chain
rule for continuous functions of bounded variation gives
\[
 R(t)^2\ge R(t_0)^2-4.84\int_0^v G_4(w)\,\dd w
       >0.780^2-4.84\cdot0.0084>0.753^2.
\]

\subsection{Retaining the contribution at the origin}

It remains to improve the assumed bound on $D$. A simple open path
to $x\ne0$ has a first edge disjoint from its remaining part. Thus
$\tau\le\delta_0+18p\,J*\tau$ by BK. Pairing with $\tau^{*3}$ gives
$I_4\le D+18pS$. A direct use of Cauchy--Schwarz loses useful
information because $\tau^{*2}$ has a large value at the origin.
Put $A=\tau^{*2}$ and $a=2/3$. By Parseval,
\[
 \Gamma-2aS+a^2 I_4
 =\|J*A-aA\|_2^2
 \ge\big(aA(0)-(J*A)(0)\big)^2 .
\]
Here $A(0)\ge1+18p_0^2>1.06$, whereas $(J*A)(0)\le0.172$ by
Lemma~\ref{lem:upper}. Together with $S\ge0$ and \eqref{eq:stop}
this yields
\[
 (2a-1.08a^2)S\le\Gamma+1.4a^2-(1.06a-0.172)^2.
\]
Integrating and applying \eqref{eq:time} gives
\[
 \int_{t_0}^t S(u)\,\dd u
 \le\frac{0.0112+0.0148\big[1.4a^2-(1.06a-0.172)^2\big]}
          {2a-1.08a^2}<0.0194 .
\]
Lemma~\ref{lem:upper} with test $A$, whose transform is $T^2\ge0$,
gives $\dot D\le3\cdot0.9904(68/81)S$. Consequently
\[
 D(p)\le1.351+3\cdot0.9904(68/81)\cdot0.0194<1.4 .
\]

All six inequalities in \eqref{eq:stop} have now improved strictly.
If one failed before $t_c$, continuity would give a first equality
on a compact subcritical interval, contradicting these improvements.
Thus the conclusions hold for all $t_0\le t<t_c$. For fixed $x$,
connection is a union of finite path events, so approximation by
finite boxes gives $\tau_p(x)\uparrow\tau_{p_c}(x)$ as $p\uparrow p_c$.
Monotone convergence in \eqref{eq:triangle} preserves the same explicit
upper bound. This proves Theorem~\ref{thm:main}.\hfill$\square$
\section{The joining bond and the susceptibility rate}\label{sec:rate}

We derive the two estimates on $R$ used above. In the upper bound
we retain an explicit positive error term. Section~\ref{sec:marks}
will estimate that same term from the other side for a different test
function. For the lower bound we estimate how quickly the rate can
decrease as clusters merge. Both arguments build on
Graham~\cite[Propositions 1 and 2]{Graham}.

\subsection{An identity for even tests}

Write $\E_e$ for averaging over a uniform neighbour $e$ of zero.
Delete the edge $0e$ from the lattice to obtain $H$. Let
$K=C_H(0)$ be the open cluster of the origin in $H$. For $i=0,e$ put
\[
 \tau_i(x)=\tau(x-i),\qquad
 \eta_i(x)=\PP_H(i\leftrightarrow x),\qquad
 \zeta(x)=\PP_H(0\leftrightarrow x,\ e\leftrightarrow x).
\]
Write $\xi_i=\eta_i-\zeta$, $\psi=(\tau_0+\tau_e)/2$.
For any graph $U$ write $\tau^U(i,w)=\PP_U(i\leftrightarrow w)$
and $f_U(i)=\sum_w\tau^U(i,w)$, with zero for a missing endpoint.
The notation $U\setminus A$ removes the vertices of $A$ and all
incident edges.

For a bounded even test $f$ set
\[
 [a,b]_f=y^{-2}\sum_{x,w} a(x)b(w)f(w-x),\qquad
 A=[\tau_0,\tau_0]_f,\qquad C=\E_e[\tau_0,\tau_e]_f .
\]
The loss from deleting the first cluster is the linear functional
\[
 L_e(f)=y^{-2}\E_H\!\left[
  \ind_{\{e\notin K\}}\sum_{x\in K,w} f(w-x)
   \big(\eta_e(w)-\tau^{H\setminus K}(e,w)\big)\right].
\]
The difference inside the sum is evaluated with $K$ fixed, in a fresh
configuration. Define
\begin{equation}\label{eq:loss}
 \mathcal L(f)=\E_e\!\left[(1-p)[\zeta,\psi]_f+
              p[\zeta,\zeta]_f+qL_e(f)\right].
\end{equation}
All three summands are nonnegative for $f\ge0$. We claim
\begin{equation}\label{eq:join}
 \frac{\sum_x f(x)\dot\tau(x)}{\alpha y^2}
   =(1+c)C-cA-\mathcal L(f).
\end{equation}

To see this, translate the oriented pivotal edge to $0e$.
The original starting point becomes a vertex $x$ in $K$, and its
target becomes $w$ in the exterior cluster of $e$. The test on the
original displacement becomes $f(w-x)$. Given $K$ and $e\notin K$,
the outside configuration is an independent percolation on
$H\setminus K$. The closed edge costs $1-p$ and the orientation
average includes $1/18$. Dividing by $\alpha y^2$ therefore gives
$q\E_e([\xi_0,\eta_e]_f-L_e(f))$.
Reflection in the midpoint of $0e$ allows us to replace
$[\xi_0,\eta_e]_f$ by the average of this bracket and
$[\eta_0,\xi_e]_f$. Restoring the edge yields
$\tau_i=\xi_i+p\xi_{i'}+\zeta$, where $i'$ is the other endpoint.
In particular
\[
 \xi_0+\xi_e=2(\psi-\zeta)/(1+p),\qquad
 \xi_0-\xi_e=(\tau_0-\tau_e)/(1-p).
\]
The averaged bracket equals $[\xi_0,\xi_e]_f+
[\xi_0+\xi_e,\zeta]_f/2$. Expand its first term as the difference
of the brackets of the sum and difference with themselves, divided by
four. Substitution gives \eqref{eq:join}.

Taking symmetrized point indicators and dropping the loss gives
\begin{equation}\label{eq:spatial}
 \dot\tau\le \alpha\big((1+c)J-c\delta_0\big)*\tau^{*2}
 \quad\text{in space}.
\end{equation}
For the constant test define
\[
 V=\E_H|K|/y,\qquad M=y^{-1}\E_H[|K|\ind_{\{e\in K\}}],\qquad
 D_{\rm del}=y^{-2}\E_H\!\left[|K|\ind_{\{e\notin K\}}
       (f_H(e)-f_{H\setminus K}(e))\right].
\]
By symmetry these do not depend on the chosen neighbour. Integration
of the restored-edge identity and the pivotal formula just proved give
\begin{equation}\label{eq:delrate}
 V=\frac{1+pM}{1+p},\qquad R=(1-p)\big[V(V-M)-D_{\rm del}\big],
 \qquad \mathcal L(1)=1-R/\alpha .
\end{equation}

\subsection{An upper bound from square detours}

\begin{lemma}\label{lem:upper}
Assume \eqref{eq:stop}. Then $(J*\tau^{*2})(0)<0.172$ and $R\le0.9904\,\alpha$. More generally, if $f$ is nonnegative, even and summable
with $\widehat f\ge0$, or $f=1$, then
\[
 \sum_x f(x)\dot\tau(x)\le0.9904\,\alpha
             \sum_x f(x)(J*\tau^{*2})(x).
\]
\end{lemma}
\begin{proof}
For a summable test the Fourier expression for the bracket has
nonnegative weight $\widehat f/y^2$. For $f=1$ it is the product
of the two normalized sums. In either case it is positive
semidefinite, so $0\le C\le A$ and
$[\tau_u,\psi]_f\le A$ for every $u$. Let $e_1,e_2$ be distinct
coordinate basis vectors and put
$U_1=\tau^{*2}(e_1)$, $U_2=\tau^{*2}(e_1+e_2)$.
For each of the sixteen directed unit vectors $a$ orthogonal to $e$,
consider the three-edge detour $0,a,a+e,e$, with vertex set $F_a$.
Require its edges open and $x$ connected to $F_a$. This implies the
event in $\zeta(x)$ and has probability $p^3\PP(x\leftrightarrow F_a)$,
because first hitting $F_a$ uses no internal edges. For two different
directions the edge sets are disjoint. The intersection of their
events costs at most $p^6\sum_{v\in F_a\cup F_{a'}}\tau_v(x)$ by
first hitting the union, which contains six vertices.

Apply the first two terms of inclusion-exclusion to this union of
events and again to the single-site connections to $F_a$. The overlap
of connections to $v,w\in F_a$ is at most
$\sum_u\tau_u(x)\tau(v-u)\tau(w-u)$ by decomposing a connecting tree
into three edge-disjoint paths and applying BK. After pairing with
$\psi$ this costs at most $A\tau^{*2}(v-w)$. Each square has four
sides and two diagonals. The four single-site contributions averaged
in $a,e$ sum to $A+2C+C_2$, where $C_2$ is the bracket for a diagonal
displacement averaged in its directions. Indeed the two endpoints
contribute $A+C$ and the opposite side contributes $C+C_2$.
Moreover $A-2C+C_2\ge0$, since its Fourier multiplier against
$y^{-2}\widehat f T^2$ is the average of
$(1-\cos k_i)(1-\cos k_j)$ over $i\ne j$. For the constant test
this difference vanishes. Hence
\[
 \E_e[\zeta,\psi]_f\ge64p^3 C-LA,\qquad
 L=16p^3(4U_1+2U_2)+720p^6,
\]
where $720=6\binom{16}{2}$.

We verify $U_1<0.172$ and $U_2<0.060$. Put
$U=(J^{*2}*\tau^{*2})(0)$. At $p_0$ the nonbacktracking walk sum
of \eqref{start:nbw} majorizes $\tau$ in space. Its limiting
transform is $(16/17)/(1-\lambda)$. Expanding below the endpoint
and passing to the limit by monotone convergence of the walk sums gives
\[
 U_1(t_0)\le(16/17)^2\sum_{i\ge1}2i q_i<0.153,\qquad
 U(t_0)\le(16/17)^2\sum_{i\ge1}(2i-1)q_i<0.093 ,
\]
where $q_i=\int\lambda^{2i}$. The first sixteen terms of the
two sums are below $0.171819$ and $0.104079$ by
Lemma~\ref{lem:returns}. Each tail is at most
$0.92\int_{16.5}^\infty x^{-7/2}\,\dd x<0.000333$
by convexity on the intervals centred at the integers.
By \eqref{eq:russo} and directional symmetry,
$\dot U_1\le2\int\lambda^2T^3$ and
$\dot U\le2\int\lambda^3T^3\le2\int\lambda^2T^3$.
H\"older's inequality in time and frequency bounds each increment by
$2(0.015/18)^{1/4}(0.02)^{3/4}<0.019$ using
\eqref{eq:stop}--\eqref{eq:time}. This proves the first bound.
Separating the zero displacement and the sixteen perpendicular
choices in $J^{*2}$ gives $18U\ge1+18p_0^2+16U_2$, proving the second.

Thus $c\ge(1-p)L$ and throughout the interval
\[
 (1-p)(64p^3-L)\ge
 0.94\big[16p_0^3(4-0.688-0.120)-720(0.060)^6\big]>0.0096.
\]
In \eqref{eq:join} the saving from $C$ is at least
$(c-(1-p)L)(A-C)+(1-p)(64p^3-L)C\ge0.0096C$.
Since $y^2 C=\sum_x f(x)(J*\tau^{*2})(x)$, this proves the test inequality. Taking $f=1$ gives the bound on $R$.
\end{proof}

\subsection{The decrease of the rate under cluster mergers}

\begin{lemma}\label{lem:merger}
Under \eqref{eq:stop}, $R+2.42\Gint$ is nondecreasing.
\end{lemma}
\begin{proof}
We first record two estimates that retain the effect of a missing
edge. For any subgraph $U$ missing at least one incident edge at $x$,
\begin{equation}\label{eq:tree}
 \E_U[|C_U(x)|\ind_{\{u\in C_U(x)\}}]\le Vy\,\tau^{*2}(u-x).
\end{equation}
For $u=x$ use domination by the graph with one edge removed. Otherwise
choose the shortest open simple path from $x$ to $u$, breaking ties
by a fixed order. Given that the edges of a specified path are open,
its selection is decreasing in all other edges. Every vertex of the
cluster can be reached from some vertex $w$ of this path using none of
the path edges, by taking a last departure. After deleting the path
edges each such $w$ lacks an incident edge. By Harris's
inequality~\cite{Harris} the conditional expected number reached from
$w$ off those edges is at most $Vy$. The probability that the selected
path passes through $w$ is at most $\tau(w-x)\tau(u-w)$ by BK.
Summation gives \eqref{eq:tree}.

For a deterministic set $A$ and a graph missing an edge at $z$,
\begin{equation}\label{eq:delete}
 0\le f_U(z)-f_{U\setminus A}(z)\le Vy\sum_{u\in A}\tau(u-z).
\end{equation}
If $z\in A$, the summand $u=z$ suffices. Otherwise expose the cluster
$F$ of $z$ off $A$. A lost target lies outside $F$. The last exit
from $F$ on a path to it must lead to a site $u$ of $A$ in open
contact with $F$. Given $F$, the contacts use edges independent of
the configuration on $U\setminus F$. Each potential contact site
loses an incident edge when $F$ is removed. Thus its expected
contribution is at most $Vy$ times the probability of contact,
which before conditioning is bounded by $\tau(u-z)$.

In a free finite cube $\Lambda$ of size $n$, write $s_A=|A|$ for
a cluster size and $r_{AB}=\sum_{x\in A,z\in B}J(z-x)$. Distinct
clusters $A,B$ merge at rate $r_{AB}$ because all contact edges are
closed. Let $y_\Lambda$ be the mean susceptibility over roots.
The generator applied successively to the sum of squares and to its
drift gives, with ordered distinct indices,
\begin{align*}
 n y_\Lambda&=\E\sum_A s_A^2,\qquad
 n\dot y_\Lambda=\E\sum_{A\ne B}s_As_Br_{AB},\\
 n\ddot y_\Lambda
 &=2\E\sum_{A,B,C\ {\rm distinct}}s_As_Cr_{AB}r_{BC}
    -\E\sum_{A\ne B}s_As_Br_{AB}^2 .
\end{align*}
Indeed, merging $A,B$ removes their two ordered terms and adds
$2s_Ar_{BC}s_C+2s_Br_{AC}s_C$ for each other $C$ in the drift.

Expose the middle cluster $B$ of the triple sum. Put $U=\Lambda\setminus B$,
$d_B(x)=\sum_{w\in B}J(x-w)$ and $F_B=\sum_{x\notin B}d_B(x)f_U(x)$.
Since $n\dot y_\Lambda=\E\sum_Bs_B F_B$, Cauchy--Schwarz gives
$\E\sum_B F_B^2\ge n\dot y_\Lambda^2/y_\Lambda$.
This square uses independent exterior clusters. For exterior endpoints
$x,z$ with $d_B(x)d_B(z)>0$, the excess of the independent product
over the contribution from distinct clusters is
\[
 \E_U\!\left[|C_U(x)|
  (f_U(z)-f_{U\setminus C_U(x)}(z))\right]
 \le V^2y^2\tau^{*3}(z-x)
\]
by \eqref{eq:delete} and \eqref{eq:tree}. Both endpoints lack an
edge to $B$.

For clarity, expand the two factors $d_B$ as contacts $(w,x),(w',z)$
with $w,w'\in B$. Distinct contacts must both be closed. Summing over
$B$ gives at most $(1-p)^2\tau(w'-w)$ for this event, since after
conditioning on the closures $w,w'$ still have to be connected.
Reversed contacts are impossible. For identical contacts the excess
is exactly $f_U(x)^2\le V^2y^2$, and only one closure is needed.
Extending the nonnegative sums to the full lattice for each root $w$,
the excess of $\E\sum_B F_B^2$ over the triple sum, divided by
$ny^2$, is at most
\[
 V^2\left[(1-p)^2\left(\Gamma-\frac{\tau^{*3}(0)}{18}\right)
            +\frac{1-p}{18}\right].
\]
Indeed the unrestricted convolution has factors $J,J,\tau,\tau^{*3}$
and the diagonal has weight $\sum_x J(x)^2=1/18$.

In the negative pair sum the two contacts run between the same
clusters. With both contact edges removed, the trees in the two
clusters joining their respective endpoints to a size-counting target
are disjoint. BK for these two tree events followed by
\eqref{eq:tree} for each sum over targets gives the product
$V^2y^2\tau^{*2}(w'-w)\tau^{*2}(z-x)$ for distinct contacts,
in addition to the two closures. Identical contacts require just one
closure and cost at most $V^2y^2$ by BK for the two connections to
the targets. Thus the pair sum divided by $ny^2$ is bounded by
\[
 V^2\left[(1-p)^2\left(\Gamma-\frac{(\tau^{*2}(0))^2}{18}\right)
             +\frac{1-p}{18}\right].
\]
The diagonal subtractions cover all three single-closure terms, since
$\tau^{*2}(0)\ge1+18p^2$, $\tau^{*3}(0)\ge1+54p^2$ and
\[
 (1-p)\big[2\tau^{*3}(0)+(\tau^{*2}(0))^2\big]
 \ge(1-0.061)(3+144p_0^2)>3 .
\]
Consequently
\[
 \frac{\dd}{\dd t}\frac{\dot y_\Lambda}{y_\Lambda^2}
 \ge-3V^2(1-p)^2\Gamma\,(y/y_\Lambda)^2 .
\]

Integrate between any two times in the interval and exhaust by cubes.
The proportion of roots at bounded distance from the boundary tends
to zero. At interior roots the size variables and the indicator that
two neighbours are separated converge by finiteness of their clusters.
The first two generator formulas are dominated in expectation by the
cluster sizes and the products of neighbouring sizes at the upper
endpoint. These products are integrable by Cauchy--Schwarz and the
three-arm tree bound $\E|C(0)|^2\le y^3$. The limiting second formula
is precisely the pivotal formula for $\dot y$. Since $y_\Lambda\ge1$,
dominated convergence gives $\dd R\ge-3V^2(1-p)^2\Gamma\,\dd t$ in
integrated form.

Finally, \eqref{eq:loss} and \eqref{eq:delrate} imply
$(1-p)M\le1-R/\alpha$. Using the weaker bounds $R\ge0.70$ and
$p\le0.061$ yields
\[
 M\le m_1=\frac{1-0.70/(68/81)}{1-0.061},\qquad
 3V^2(1-p)^2\le3\left(\frac{1+p_0m_1}{1+p_0}\right)^2(1-p_0)^2<2.42.
\]
This proves the assertion.
\end{proof}
\section{A detour with two marked vertices}\label{sec:marks}

We return to \eqref{eq:join}. Bounding the loss by its total mass is
sufficient to prevent upward crossings at height $3/4$. To control
modes close to one, we retain the displacement between two vertices
on a single path.

\begin{lemma}\label{lem:loss}
Under \eqref{eq:stop} there is a number $B(t)\ge0$ independent of $k$ with
\[
 B(t)\le0.08696+3\bar q(16/17)\Gint(t).
\]
At each frequency, with $d=1-h$,
\begin{align}
 \partial_v h&\le(\alpha/R)(1+h^2)-1-h,\label{eq:cross}\\
 \frac R\alpha(\partial_v d+d)
 &\ge (1-B)(1-h^2)+h^2\big[(1+c-\bar q D/3)\sigma-\bar q M_3(k)\big].
 \label{eq:markclaim}
\end{align}
\end{lemma}
\begin{proof}
For $f(x)=\cos(k\cdot x)$ we have $A=h^2$, $C=\lambda h^2$.
Since $\mathcal L$ is positive, $|\mathcal L(f)|\le\mathcal L(1)=1-R/\alpha$.
Now $Ry^2(\partial_v h+h)=\widehat{\dot\tau}$ and
$(1+c)\lambda-c\le1$. Substitution in \eqref{eq:join} gives
\eqref{eq:cross}.

\paragraph{The two marks.}
Take two independent configurations on $H$. Let $b_e(u,z)$ be the
probability of a vertex-simple path from $0$ to $e$ visiting $u$
and then $z$, open up to $z$ in the first configuration and from $z$
onwards in the second. Empty pieces are allowed, so $u=0$, $u=z$
and $z=e$ are permitted. Define
\[
 w_e(z)=
 \begin{cases}1&z=e,\\ \bar q&z\ne e,\end{cases}
 \qquad B=\E_e\sum_{u,z}w_e(z)b_e(u,z).
\]
The smaller weight at the endpoint will account for the two terms
of \eqref{eq:loss} that precede the deletion loss.
The three path segments have disjoint witnesses in the product of
the two edge spaces. BK gives
\begin{equation}\label{eq:pieces}
 b_e(u,z)\le\tau(u)\tau(z-u)\tau(e-z).
\end{equation}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.25cm,y=.78cm,thick]
\draw[gray,densely dotted] (0,0)--(1,0);
\draw[sea,very thick] (0,0)--(-1,0)--(-1,1)--(2,1);
\draw[ink,very thick,dashed] (2,1)--(2,0)--(1,0);
\draw[sea] (0,1)--(0,2);
\foreach \x/\y in {0/0,-1/0,-1/1,0/1,1/1,2/1,2/0,1/0,0/2}
  \fill[ink] (\x,\y) circle (1.8pt);
\node[below] at (0,0) {$0$};
\node[below] at (1,0) {$e$};
\node[above left] at (0,1) {$u$};
\node[above] at (2,1) {$z$};
\node[above] at (0,2) {$x$};
\draw[sea,very thick] (3,1.65)--(3.6,1.65) node[right,black,font=\small]{first configuration};
\draw[ink,very thick,dashed] (3,0.85)--(3.6,0.85) node[right,black,font=\small]{second configuration};
\draw[gray,densely dotted] (3,0.05)--(3.6,0.05) node[right,black,font=\small]{deleted bond};
\end{tikzpicture}
\caption{The branch to $x$ leaves the first path at $u$. At $z$ the
path switches configurations. The second path avoids the strict
ancestors of $z$ in the first tree.}\label{fig:path}
\end{figure}

For every bounded nonnegative even $f$, we claim that
\begin{equation}\label{eq:array}
 \mathcal L(f)\le \E_e\sum_{u,z}w_e(z)b_e(u,z)[\tau_u,\tau_z]_f .
\end{equation}
First consider $z=e$. On the event defining $\zeta(x)$ take a
simple open path from zero to $e$ and connect $x$ to its first point
of contact $u$ with that path. These are disjoint witnesses, so
$\zeta(x)\le\sum_u b_e(u,e)\tau_u(x)$. Since $\zeta\le\psi$ and
$[\zeta,\psi]_f=[\zeta,\tau_e]_f$ by reflection, the $z=e$ terms
of \eqref{eq:array} cover both of the first two terms of
\eqref{eq:loss}, because their coefficients sum to one.

For the deletion term, work on $e\notin K$. Select an open spanning
tree of the finite first cluster $K$, rooted at zero. In the second
configuration delete vertices of $K$ in an order that puts parents
before children. Let $S$ be the set already deleted just before
deleting $z$. The decrease of the connection probability from $e$ to
$w$ at this step is at most
\begin{equation}\label{eq:step}
 \tau^{H\setminus S}(e,z)\,\tau_z(w).
\end{equation}
Indeed, on loss every simple open path to $w$ just before deletion
uses $z$. Splitting one there gives the bound by BK. If $w$ was
already deleted the decrease is zero.

For fixed $x,z$ average the first factor of \eqref{eq:step} against
$\ind_{\{e\notin K,\ x,z\in K\}}$ in the first configuration. This is
a probability on the product space. Concatenate the first tree path
to $z$ and the reverse of a simple second path from $e$ to $z$ off $S$.
All strict ancestors of $z$ lie in $S$, so the concatenation is simple.
The branch to $x$ leaves the tree path at some $u$, possibly $z$
(Figure~\ref{fig:path}).
Its segment from $u$ to $x$ shares no edge with the prefix. Any
geometric overlap with the suffix uses a different copy of the edge
space. Thus the event under consideration implies disjoint occurrence
of the path event defining $b_e(u,z)$ and a first-configuration
connection from $u$ to $x$ for some $u$. We drop the tree selection,
ordering and separation requirements \emph{before} applying BK to
these increasing events. The result is bounded by
$\sum_u b_e(u,z)\tau_u(x)$. Multiplying by $\tau_z(w)f(w-x)/y^2$
and summing the successive decreases, with $q\le\bar q$, proves \eqref{eq:array}.
The reasoning includes $z=0$ and branches of length zero.

\paragraph{Growth of the mass.}
A simple detour of length $n$ has $n+1$ pairs of marks with
$z=e$ and $\sum_{i=0}^{n-1}(i+1)=n+\binom n2$ with $z\ne e$.
For each pair the probability that this path works is $p_0^n$ at
the initial time. By Proposition~\ref{prop:start},
\[
 B(t_0)\le B_0+L_0+\bar q(L_0+Z_0)
 \le0.004347+0.01725+1.124(0.01725+0.0409)<0.08696 .
\]
In a finite box differentiate each path event in the product space.
After a closed pivotal edge is opened every witness uses that copy
of the edge. Choose one such witness. Removing the pivotal divides
one of the three pieces into two, leaving four disjoint open pieces.
The disjoint connections in the graph with that copy removed are
independent of its closed state. Apply BK there and then dominate
each connection by the unrestricted one. For instance, for the
middle piece the contribution before weighting is at most
\[
 (1-p)\E_e\sum_{u,z,a,b}
 \tau(u)\tau(a-u)J(b-a)\tau(z-b)\tau(e-z)=(1-p)\Gamma .
\]
The edge is oriented along the path. Its copy is determined by the
piece, so the closed pivotal costs $(1-p)/18$ exactly once. Each
of the other two pieces gives the same convolution. Integrating
and letting the box increase proves the claimed bound for $B$
by monotone convergence, since $1-p\le16/17$ and $w_e(z)\le\bar q$.

\paragraph{Displacement.}
Let $f(x)=1-\cos(k\cdot x)$. Then
$[\tau_u,\tau_z]_f=1-h^2+h^2 f(z-u)$. By \eqref{eq:pieces},
\[
 \E_e\sum_{u,z}b_e(u,z) f(z-u)
 \le\sum_x f(x)\tau(x)(J*\tau^{*2})(x)
 =\int\lambda(\ell)X^2(X-Y)\,\dd\ell ,
\]
where $X=T(\ell)$ and $Y=T(\ell+k)$. The remainder
$X^2(X-Y)-(X^3-Y^3)/3$ is nonnegative by convexity. Replacing
$\lambda$ by one on this remainder gives an upper bound equal to
$M_3(k)$, since the integral of the difference of cubes vanishes.
For the part kept with its multiplier, sign and coordinate symmetry give
\[
 \int\lambda(\ell)(X^3-Y^3)\,\dd\ell
 =\sigma(k)\int\lambda T^3\le\sigma(k)D .
\]
Thus \eqref{eq:array} bounds $\mathcal L(f)$ by
$B(1-h^2)+\bar q h^2(M_3(k)+\sigma D/3)$. Inserting this in
\eqref{eq:join} with $A=1-h^2$ and $C=1-\lambda h^2$ proves
\eqref{eq:markclaim}.
\end{proof}
\section{A uniform estimate for the shifted triangle}\label{sec:shift}

\begin{lemma}\label{lem:shift}
Assume \eqref{eq:stop}. At every frequency $\theta$,
\[
 M_3(\theta)\le0.80\,\sigma(\theta)
      +0.022\max_{0\le w\le v}e^{0.53(v-w)}(1-h(w,\theta)).
\]
\end{lemma}
\begin{proof}
Fix $\theta$ and $\delta=0.53$, put $W(x)=1-\cos(\theta\cdot x)$ and abbreviate
$\sigma=\sigma(\theta)$ and $d_\delta(v)=\max_{0\le w\le v}e^{\delta(v-w)}(1-h(w,\theta))$.
We estimate a sequence of diagrams with one marked displacement,
\[
 M_j=\sum_x W(x)\tau(x)\tau^{*(j-1)}(x),\qquad 3\le j\le9.
\]
If $X=T(k)$, $Y=T(k+\theta)$, reflection $k\mapsto-k-\theta$
interchanges $X,Y$. Thus
\[
 M_j=\int X^{j-1}(X-Y)
      =\tfrac12\int(X-Y)(X^{j-1}-Y^{j-1}).
\]

\paragraph{A signed multiplier.}
In space, each differentiated factor of $M_j$ is tested against
a nonnegative function. We can therefore apply \eqref{eq:spatial}
before taking Fourier transforms. With $\mu=(1+c)\lambda-c$ we get
\[
 \dot M_j\le\alpha\int\mu
 \big[X^2(X^{j-1}-Y^{j-1})+(j-1)X^j(X-Y)\big].
\]
The first summand differentiates the factor carrying $W$. Each other
factor pairs with $W\tau$ convolved with $\tau^{*(j-2)}$.
In both terms the shifts by $\theta$ and $-\theta$ give equal
integrals by reflection.

The bracket can have either sign. For $0<r<j+1$ the weighted
arithmetic-geometric mean inequality gives
\[
 X^{j+1-r}(X^r-Y^r)-\frac{r}{j+1}(X^{j+1}-Y^{j+1})\ge0 .
\]
Apply this with $r=j-1$ and $r=1$. Replace $\mu$ by its upper
bound one only on the two nonnegative remainders. The differences
of powers alone integrate to zero, whereas by signed permutation
symmetry
\[
 \int\mu(X^{j+1}-Y^{j+1})
   =(1+c)\sigma\int\lambda X^{j+1}\le(1+c)\sigma I_{j+1}.
\]
To estimate the first unweighted integral, use the interchange of
$X,Y$ to write it as
$\tfrac12\int(X^2-Y^2)(X^{j-1}-Y^{j-1})$.
For $X\ge Y\ge0$ we have
\[
 (X+Y)(X^{j-1}-Y^{j-1})\le\frac{2(j-1)}j(X^j-Y^j).
\]
Indeed for $X>Y$ division by $X-Y$ reduces this to
$2\sum_{i=1}^{j-2}X^iY^{j-1-i}\le(j-2)(X^{j-1}+Y^{j-1})$,
again by the weighted arithmetic-geometric mean inequality.
Interchanging the variables on the other half gives an upper bound
$2(j-1)M_{j+1}/j$ for the integral. The second unweighted integral
including its coefficient is $(j-1)M_{j+1}$. Since $1+c<1.14$,
\begin{equation}\label{eq:shiftode}
 \dot M_j\le\alpha(a_j M_{j+1}+b_j\sigma I_{j+1}),\qquad
 a_j=j+1-2/j,\quad b_j=1.14\,\frac{2(j-1)}{j+1}
\end{equation}
for $3\le j\le8$. Likewise $\dot I_j\le j\alpha I_{j+1}$ follows
by testing \eqref{eq:spatial} against $j\tau^{*(j-1)}$.

\paragraph{The initial marked moment.}
Let $F,G,m,a$ be as in Proposition~\ref{prop:walk}. Averaging
$W(gu)$ over the signed coordinate permutations $g$ gives an upper
bound $\sigma |u|_2^2$. Indeed sign averaging gives one minus a
product of cosines, which is bounded by the sum of one minus each
cosine. Use $1-\cos(nz)\le n^2(1-\cos z)$ for integer $n$ and
average the permutations. Since the walk sum is invariant under
these symmetries, Parseval's identity and \eqref{walk:claim} give
\begin{align*}
 M_j(t_0)
 &\le \sigma\sum_u |u|_2^2F(u)F^{*(j-1)}(u)
   =\sigma(j-1)\int\widehat F^{j-2}|\nabla\widehat F|^2\\
 &\le\sigma(j-1)1.07^2\int G^{j+2}|\nabla\lambda|^2
   =\sigma L_j,\qquad
 L_j=\frac{(j-1)1.07^2}{(j+1)a}\int\lambda G^{j+1}.
\end{align*}
The last equality follows by integrating the divergence of
$G^{j+1}\nabla\lambda$ and using $\Delta_k\lambda=-\lambda$.
The exponential moment of $F$ justifies the differentiations.
Spatial domination also gives $I_j(t_0)\le\int G^j$.

\paragraph{Integrating the inequalities.}
Put $\alpha_0=68/81$, $\beta_0=\alpha_0/b$ and
$U_8=U_9=0.000080$. Recursively set
\[
 U_j=\frac{90^{3-j}\int G^j+j\beta_0 U_{j+1}}{j-3},
 \qquad j=7,6,5,4 .
\]
Then $\int_0^v H_j(w)\,\dd w\le U_j$ for $4\le j\le9$.
For $j=8,9$ use \eqref{eq:stop} and $h\le1$. For lower indices
integrate $\partial_v H_j\le-(j-3)H_j+j\beta_0 H_{j+1}$, using
$y_0\ge90$ and dropping the nonnegative terminal value.

Write $P_j=\prod_{\ell=3}^{j-1}a_\ell$, with $P_3=1$.
Iterate \eqref{eq:shiftode} with $\alpha\le\alpha_0$.
At level $j$ there are $j-3$ ordered time integrations before the
initial value, giving the factor $(t-t_0)^{j-3}/(j-3)!$. For an
inhomogeneous term inserted at time $u$ the same volume has $u$
in place of $t_0$. Explicitly,
\begin{align*}
 M_3(t)\le{}&
 \sum_{j=3}^8\frac{P_j\alpha_0^{j-3}}{(j-3)!}
 \left[(t-t_0)^{j-3} M_j(t_0)
  +\alpha_0 b_j\sigma\int_{t_0}^t(t-u)^{j-3}I_{j+1}(u)\,\dd u\right]\\
 &+\frac{P_9\alpha_0^6}{5!}\int_{t_0}^t(t-u)^5 M_9(u)\,\dd u .
\end{align*}
Fourier inversion gives $\tau^{*8}(x)\le I_8$, whence at an earlier
time $u$, writing $w=\log(y(u)/y_0)$,
\[
 M_9(u)\le I_8(u)y(u)(1-h(w,\theta))
 \le I_8(u)y(u)e^{-\delta(v-w)}d_\delta(v).
\]
Use $t-u\le1/(b\,y(u))$ from \eqref{eq:time} and
$\dd u=\dd w/(R\,y(u))$. In the last term the powers of $y$ give
$I_8/y^5=H_8$. In each other integral they give $I_{j+1}/y^{j-2}=H_{j+1}$.
Thus
\[
 M_3(t)\le
 \sigma\sum_{j=3}^8\frac{P_j\beta_0^{j-3}}{(j-3)!}
 \left[\frac{L_j}{90^{j-3}}+\beta_0 b_j U_{j+1}\right]
 +d_\delta(v)\frac{P_9}{5!}\beta_0^6\Hint_\delta(v).
\]
This is where the weight on the past values of $H_8$ is used.

For clarity, the following table gives upper bounds for $U_{j+1}$
and for the two summands multiplying $\sigma$ after distributing the
prefactor. They follow by inserting the bounds of
Lemma~\ref{lem:integrals} in the preceding expressions, with
$\beta_0<1.119$ and $a>1.052$. The entries are rounded upwards
after evaluation.
\[
\begin{array}{@{}r|rrr@{}}
 j & U_{j+1} & \text{initial term} & \text{integral term}\\
 \hline
 3&0.029295&0.42445&0.03738\\
 4&0.001456&0.10095&0.00832\\
 5&0.000397&0.04795&0.00633\\
 6&0.000165&0.04080&0.00588\\
 7&0.000080&0.04506&0.00561\\
 8&0.000080&0.05614&0.01003
\end{array}
\]
The last two columns sum to less than $0.80$ together. Finally,
$P_9/5!=315$ and $315(1.119)^6\cdot0.000035<0.022$. This proves
the lemma.
\end{proof}
\section{Integrating the large modes}\label{sec:cap}

\begin{lemma}\label{lem:cap}
Assume \eqref{eq:stop} and \eqref{eq:shape} on a compact interval
beginning at $t_0$. At every time in this interval,
\[
 \int_0^v H_8(w)\,\dd w<0.000078\,(y_0/145)^3,\qquad
 \Hint_{0.53}(v)<0.000034,\qquad
 \int_0^v G_4(w)\,\dd w<0.0084.
\]
\end{lemma}

\begin{proof}
Write $a=93.5$, $s=0.71$, $r=3/4$, $n=25$ and
$\beta=1.108>0.9904(68/81)/0.751$. For $j\ge4$ we have
\begin{equation}\label{eq:moment}
 \partial_v G_j\le-(j-3)G_j+j\beta G_{j+1},\qquad
 \partial_v H_j\le-(j-3)H_j+j\beta H_{j+1}.
\end{equation}
Indeed, differentiation of $y^{3-j}$ gives the negative terms.
For the other terms apply Lemma~\ref{lem:upper} with the tests
$J^{*2}*(\tau/y)^{*(j-1)}$ and $(\tau/y)^{*(j-1)}$, respectively.
Both are nonnegative in space and frequency. The resulting integrals
involve $\lambda^3 h^{j+1}$ and $\lambda h^{j+1}$, bounded by
$\lambda^2 h^{j+1}$ and $h^{j+1}$. Both integrals are themselves
nonnegative by spatial convolution.

The choice of $n$ gives $g=n-3-n\beta r=1.225>0$. Put
$E(v)=y^3\int h^n(h-r)_+$. Then $H_{n+1}\le rH_n+E$, so
\begin{equation}\label{eq:high}
 \partial_v H_n\le-gH_n+n\beta E .
\end{equation}
Only the part of the torus with $h>r$ enters the source $E$.

\paragraph{Volume near zero.}
Put $A=9/2$ and $x=a e^{sv}\sigma(k)$. By \eqref{eq:shape} the
integrand of $E/y^3$ is at most $(1+x)^{-25}((1+x)^{-1}-r)_+$,
which vanishes for $x\ge1/3$. On $[-\pi,\pi]^9$ set
$u_i=2\sin(k_i/2)$, so $\sigma=|u|^2/18$. On the support above,
the inverse Jacobian satisfies
\[
 \prod_i(1-u_i^2/4)^{-1/2}
 \le(1-|u|^2/4)^{-1/2}\le(1-18/(12a))^{-1/2}<1.009 .
\]
The volume of the Euclidean unit ball in dimension nine is
$32\pi^4/945$. Before the Jacobian factor the radial volume element
with Haar normalization is $C e^{-Asv}x^{A-1}\,\dd x$, where
\[
 C=A\frac{32\pi^4}{945(2\pi)^9}(18/a)^A<5.863\cdot10^{-10}.
\]
Write $D_1=n-A=41/2$ and $z=1-r=1/4$. The substitution $w=x/(1+x)$
gives the radial integral
\[
 P=\int_0^z w^{A-1}(1-w)^{D_1-1}(z-w)\,\dd w
   =(z-A/n)\mathrm B_z(A,D_1)+Q/n,
 \quad Q=z^A(1-z)^{D_1}.
\]
Here $\mathrm B_z$ is the incomplete beta integral up to $z$. The
identity follows by integrating the derivative of $w^A(1-w)^{D_1}$.
On $[z,1]$ use
$w^{A-1}\ge z^{A-1}+(A-1)z^{A-2}(w-z)$. It gives
\[
 \mathrm B_z(A,D_1)\le
 \frac{8!\,40!\,\pi}{4^{24}4!\,20!\,24!}
 -\frac{Q}{zD_1}\left(1+\frac{(A-1)(1-z)}{z(D_1+1)}\right).
\]
Substitution yields $P<8.16\cdot10^{-7}$. For these two estimates the bounds
$3.1415<\pi<3.1416$ suffice. Since $As-3=0.195$, we conclude
\begin{equation}\label{eq:volume}
 E(v)\le1.009\,CP y_0^3 e^{-0.195v}
       <4.83\cdot10^{-16} y_0^3 e^{-0.195v}.
\end{equation}

\paragraph{Initial moments by a beta integral.}
We first show that, for $c,l>0$ and integers $j\ge5$,
\begin{equation}\label{eq:beta-cap}
 \int\frac{\lambda^2}{(c+l\sigma)^j}
 \le T_j(c,l):=0.515\, l^{-A}c^{A-j}\mathrm B(A,j-A).
\end{equation}
Indeed the return probabilities of Lemma~\ref{lem:returns} satisfy
\[
 q_i\le 2\cdot0.515\,\mathrm B(2i-1,A)\qquad(i\ge1).
\]
For $1\le i\le15$ the table there gives
$q_i/(2\mathrm B(2i-1,A))<0.511$, using
$\mathrm B(1,A)=1/A$ and
$\mathrm B(k+1,A)=k\mathrm B(k,A)/(k+A)$.
For $i\ge16$ Cauchy--Schwarz in the gamma integral gives
$\Gamma(x+1/2)/\Gamma(x)\le\sqrt{x}$ for $x>0$. Thus
\[
 \frac{\Gamma(2i+7/2)}{\Gamma(2i-1)}
 \le (2i-1)(2i)(2i+1)(2i+2)\sqrt{2i+3}.
\]
Using $q_i\le0.46\,i^{-A}$ and $(2i-1)(2i+1)\le(2i)^2$ now gives
\[
 \frac{q_i}{2\mathrm B(2i-1,A)}
 \le \frac{0.46\,2^{A-1}}{\Gamma(A)}\frac{17}{16}\sqrt{\frac{35}{32}}<0.5 .
\]

Expand $(c+l-l\lambda)^{-j}$ in powers of $\lambda$. Odd moments
vanish, and every surviving coefficient is positive. The return bound
therefore dominates the left-hand side of \eqref{eq:beta-cap} by
\[
 0.515\int_{-1}^{1}
 \frac{(1-|t|)^{A-1}}{(c+l(1-t))^j}\,\dd t .
\]
Replace $1-|t|$ by $1-t$, put $u=1-t$ and extend the resulting
integral to $u\in[0,\infty)$. The beta integral gives
\eqref{eq:beta-cap}.

Let $T_j=T_j(1,a)$ and $J_j=\int h(0,k)^j\,\dd k$.
By \eqref{eq:data}, $\int\lambda^2h(0,k)^j\,\dd k\le T_j$.
Since $1-\lambda^2\le2\sigma$ and
$a\sigma h(0,k)\le1-h(0,k)$, we have
\[
 (1+2/a)J_j\le T_j+(2/a)J_{j-1}.
\]
Since $J^{*2}(0)=1/18$, the term at zero in the convolution
$\Gamma=(J^{*2}*\tau^{*4})(0)$ gives $\int T^4\le18\Gamma$.
Thus $J_4\le18\Gamma(p_0)/y_0^4\le18(0.487)/90^4$.
Now $T_5=0.515\,a^{-A}35\pi/128$ and $T_{j+1}/T_j=(j-A)/j$.
Successive substitution gives upper bounds $5.8,2.2,1.17,1.05$
for $J_j/T_j$ at $j=5,6,7,8$, respectively. As $T_j/T_{j+1}$
decreases, the last bound persists for all $j\ge8$. In particular
\[
 H_j(0)\le1.05\,y_0^3 T_j\quad(j\ge8),\qquad
 T_8<5.35\cdot10^{-12},\qquad G_7(0)\le y_0^3 T_7<1.5\cdot10^{-11}y_0^3 .
\]
For orders five and six use instead the walk majorant $F$ of
Proposition~\ref{prop:walk}. Applying spatial domination to the
convolution before Fourier inversion gives
\[
 G_j(0)\le y_0^{3-j}\int\lambda^2\widehat F^j
 \le y_0^{3-j} T_j(0.006936,1.0524).
\]
The same beta values yield $G_5(0)<4.23/y_0^2$ and $G_6(0)<61/y_0^3$.

\paragraph{The two time integrals.}
Fix an endpoint $v$ in the interval. For a nonnegative function $f$
on $[0,v]$ write
\[
 N_\delta(f)=\sup_{0\le u\le v}\int_0^u e^{-\delta(u-w)}f(w)\,\dd w
 \qquad (\delta\ge0).
\]
If $f'\le-df+F_1$ with $d>0$ and $F_1\ge0$, then
\begin{equation}\label{eq:convcap}
 N_\delta(f)\le \big(f(0)+N_\delta(F_1)\big)/d .
\end{equation}
Indeed, writing $e_d(u)=e^{-du}$ and using convolution on the positive
half-line, we have $f\le f(0)e_d+e_d*F_1$. Convolve with $e_\delta$.
Since $e_\delta\le1$ and $\int_0^\infty e_d=1/d$, associativity gives
\eqref{eq:convcap}. The denominator $d$ is unchanged by the weight.

By \eqref{eq:volume},
$N_\delta(E)\le4.83\cdot10^{-16} y_0^3 L_\delta$, where we may take
$L_0=1/0.195$ and $L_{0.53}=1.08$. For the second value, the maximum of
$(e^{-0.195u}-e^{-0.53u})/(0.53-0.195)$ over $u\ge0$ is
\[
 (0.195/0.53)^{0.195/(0.53-0.195)}/0.53
 < 0.37^{4/7}/0.53<1.08 .
\]
Apply \eqref{eq:convcap} to \eqref{eq:high} and then to
\eqref{eq:moment} down to order eight. Linearity in the initial
bounds and in the source gives
\[
 N_\delta(H_8)\le 1.05\,y_0^3 T_8 f_8+
 \frac{25\beta^{18}}g\frac{24\cdot23\cdot22}{7\cdot6\cdot5}N_\delta(E),
\]
where $f_{25}=1/g$ and $f_j=(1+\beta(j-A)f_{j+1})/(j-3)$ for
$j=24,\ldots,8$. Indeed the factor $j-A$ comes from
$j T_{j+1}/T_j$, and the product $\prod_{j=8}^{24}j/(j-3)$ telescopes.
The source coefficient is below $7476$. To make the scalar estimate
$f_8<1.245$ transparent, the following rows list upper bounds for
$10^4 f_j$. Each entry $b_j$ for $j<25$ satisfies
$(j-3)b_j\ge10^4+\beta(j-A)b_{j+1}$, and $gb_{25}\ge10^4$.
\begin{center}
\small
\begin{tabular}{@{}r*{9}{r}@{}}
\toprule
$j$ &25&24&23&22&21&20&19&18&17\\
$b_j$ &8164&8876&9598&10322&11040&11742&12416&13048&13623\\
\midrule
$j$ &16&15&14&13&12&11&10&9&8\\
$b_j$ &14122&14525&14809&14948&14914&14677&14206&13472&12449\\
\bottomrule
\end{tabular}
\end{center}
Consequently
\[
 N_\delta(H_8)\le y_0^3\big(1.05\cdot5.35\cdot10^{-12}\cdot1.245
       +7476\cdot4.83\cdot10^{-16}L_\delta\big).
\]
Taking $\delta=0$ and $0.53$ and using $y_0\le145$ gives the first
two bounds of the lemma.

\paragraph{Order four.}
Use $G_8\le H_8$ and \eqref{eq:convcap} with $\delta=0$. Upper bounds
$U_j$ for the integrals of $G_j$ are given, with $y=y_0$, by
\begin{align*}
 U_8&=0.000078(y/145)^3,&
 U_7&=(1.5\cdot10^{-11}y^3+7\beta U_8)/4,\\
 U_6&=(61/y^3+6\beta U_7)/3,&
 U_5&=(4.23/y^2+5\beta U_6)/2,\\
 U_4&=0.487/y+4\beta U_5 .
\end{align*}
As a positive linear combination of $y^3,y^{-1},y^{-2},y^{-3}$,
$U_4$ is convex. At $y=90$ and $145$ its values are below $0.00798$
and $0.00832$, respectively. This proves the last bound.
\end{proof}
\section{Return probabilities and lattice integrals}\label{sec:returns}

All the lattice integrals needed below can be bounded by the first
sixteen return probabilities and a common analytic estimate on the
remaining terms. We retain the leading constant in the decay estimate.

\begin{lemma}\label{lem:returns}
Let $q_i=\int\lambda^{2i}=J^{*2i}(0)$, with $q_0=1$. The odd moments
of $\lambda$ vanish. For $i\ge12$,
\begin{equation}\label{eq:ret-sharp}
 q_i\le (0.4454+4/i^2)i^{-9/2}.
\end{equation}
In particular $q_i\le0.46\,i^{-9/2}$ for $i\ge16$.
\end{lemma}

\begin{proof}
Adding $\pi$ to each coordinate changes the sign of $\lambda$.
In a return walk each axis is used equally often in either direction.
Thus for $\Phi(z)=\sum_{j\ge0}z^j/(j!)^2$,
\[
 a_i=(i!)^2[z^i]\Phi(z)^9,\qquad
 q_i=18^{-2i}\binom{2i}{i}a_i .
\]
Equating coefficients in $\Phi(\Phi^9)'=9\Phi'\Phi^9$ gives
\[
 a_0=1,\qquad i a_i=\sum_{j=1}^i(10j-i)\binom ij^2 a_{i-j}.
\]
For instance $2a_2=8\cdot4a_1+18a_0=306$ and
$q_2=6a_2/18^4$. The resulting integers and lower roundings
$l_i=\lfloor10^{12}q_i\rfloor$ are as follows.
\begin{center}
\small
\begin{tabular}{@{}rrr@{}}
\toprule
$i$ & $a_i$ & $l_i$\\
\midrule
1 & 9 & 55555555555\\
2 & 153 & 8744855967\\
3 & 3681 & 2164515910\\
4 & 111321 & 707123219\\
5 & 3965409 & 279874594\\
6 & 159700401 & 127558063\\
7 & 7071121017 & 64747123\\
8 & 337386574809 & 35755780\\
9 & 17091486402849 & 21119794\\
10 & 909016606157553 & 13174079\\
11 & 50322658889918457 & 8594559\\
12 & 2880377856928886769 & 5820242\\
13 & 169569570177502573113 & 4067440\\
14 & 10224662030381995585353 & 2919731\\
15 & 629363959548197255942481 & 2144803\\
16 & 39439533486823544576759769 & 1607474\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{A one-dimensional comparison.}
Put
\[
 B(u)=\frac1\pi\int_0^\pi e^{u\cos t}\,\dd t
      =\sum_{j\ge0}\frac{(u/2)^{2j}}{(j!)^2},\qquad
 g(u)=\sqrt{2\pi u}\,e^{-u} B(u).
\]
The series gives $B''+B'/u=B$, hence
$\mathcal Dg:=g''+2g'+g/(4u^2)=0$. Also $g(u)\to1$ as $u\to\infty$
by the substitution $t=w/\sqrt u$ and dominated convergence, using
$1-\cos t\ge2t^2/\pi^2$ on $[0,\pi]$. We claim
\begin{equation}\label{eq:bessel}
 g(u)\le z(u):=1+\frac1{8u}+\frac{2}{25u^2}+\frac1{8u^3}
 \quad (u\ge3).
\end{equation}
At $u=3$, summing through $j=7$ in the series for $B$ and
$B'(u)=\sum_{j\ge0}(u/2)^{2j+1}/(j!(j+1)!)$ gives
$4.88079<B(3)<4.8808$ and $B'(3)<3.9534$.
The tails are at most $21/20$ times their first terms by the ratio
bound. Since $e^3>20.0854$ by the terms through degree thirteen,
\[
 g(3)<1.0551<z(3),\qquad
 \frac{g'(3)}{g(3)}=\frac{B'(3)}{B(3)}-\frac56
 <-0.0233<\frac{z'(3)}{z(3)} .
\]
Direct differentiation gives
$u^5\mathcal Dz=-31u^2/800-u/4+49/32$, which changes sign once
from positive to negative on $[3,\infty)$. Hence the function
$e^{2u}(zg'-z'g)$ starts negative and first decreases and then
increases, since its derivative is $-e^{2u}g\mathcal Dz$.
It follows that $g/z$ cannot have a maximum larger than its two
endpoint values, proving \eqref{eq:bessel}.

\paragraph{Choice of exponential bound.}
Set $u=(2i+9/2)/9$ and $x=1/(2u)=9/(4i+9)$. For $i\ge12$ we
have $u\ge3$ and $0<x\le3/19$. The maximum of $s^{2i}e^{-9us}$
for $s\ge0$ occurs at $s=1-x$. By symmetry and separation of the
coordinates,
\[
 q_i\le 2(1-x)^{2i} e^{-2i} B(u)^9
   =2\left(\frac9{4\pi i}\right)^{9/2}
     \exp\left(9\left[\log g(u)+\frac12+
                 \frac{\log(1-x)}{2x}\right]\right).
\]
We have $z(u)=1+x/4+0.32x^2+x^3$. Comparing the first three
terms of the exponential series gives
$\log z(u)\le x/4+(0.32-1/32)x^2+x^3$.
Retaining four terms of the series for $\log(1-x)$ bounds the
exponent by $w=9x^2(0.123+0.875x)<0.059$. Also
\[
 i^2 w=\frac{729}{16}(1-x)^2(0.123+0.875x)<8.44 ,
\]
since the expression increases up to $x=3/19$ on this interval.
Now $2(9/(4\pi))^{9/2}<0.4454$ and
$e^w-1\le w/(1-w/2)$ by the exponential series. As
$0.4454\cdot8.44/(1-0.059/2)<4$, this proves \eqref{eq:ret-sharp}.
For $i\ge17$ the second assertion follows immediately. For $i=16$
the table gives $16^{9/2}q_{16}<262144\cdot1607475\cdot10^{-12}<0.422$.
\end{proof}

\subsection{The initial resolvent}

\begin{lemma}\label{lem:integrals}
Set
\[
 m=\frac{656}{94571},\qquad a=1.05248,\qquad
 G(k)=\frac1{m+a(1-\lambda(k))}.
\]
Then $\int G^3<1.351$ and $\int\lambda^2G^4<0.487$.
The following entries are strict upper bounds.
\[
\begin{array}{@{}c|rrrrrr@{}}
 j&4&5&6&7&8&9\\
 \hline
 \int G^j&2.05&5.64&62&2000&100000&6240000\\
 \int\lambda G^j&0.780&3.73&57&1950&99000&6200000
\end{array}
\]
\end{lemma}
\begin{proof}
We give the intermediate estimates so that the calculation uses
only a short polynomial expansion for each entry. Write $Y=m+a$,
$\rho=a/Y$ and
\[
 T_k^*=\sum_{i\ge0}i^k q_i\rho^{2i} \quad(0\le k\le8),
 \qquad 0^0=1.
\]
For each required pair $(j,d)$ let $c_{j,d,k}$ be the coefficients
of the polynomial
\[
 \sum_{k=0}^{j-1} c_{j,d,k} X^k
 =\prod_{\ell=1}^{j-1}\frac{2X+\ell-d}{\ell}.
\]
Expanding $G^j$ and dropping the odd powers after multiplication
by $\lambda^d$ gives
\begin{equation}\label{eq:momentpoly}
 \int\lambda^dG^j=Y^{-j}\rho^{-d}
       \sum_{k=0}^{j-1}c_{j,d,k} T_k^* .
\end{equation}
Indeed, the coefficient of $q_i$ before removing the common factors
is $\binom{2i-d+j-1}{j-1}\rho^{2i-d}Y^{-j}$ for $2i\ge d$.
The polynomial vanishes at $i=0$ when $d=1,2$.

\paragraph{The common tail estimate.}
We have $Y>1.05941$, $\rho^{-1}<1.0066$ and
$0.98694<\rho^2<0.98695<e^{-L}$ for $L=0.01313$.
For the last inequality use $-\log(1-t)\ge t+t^2/2$ with
$t=0.01305$. Let $F_k$ denote the part of $T_k^*$ up to $i=16$.
For $-2\le k\le8$ put
\[
 Z_k=\sum_{i\ge17}i^{\nu-1}e^{-Li},\qquad \nu=k-7/2.
\]
By \eqref{eq:ret-sharp},
\[
 T_k^*\le F_k+0.4454 Z_k+4 Z_{k-2}\qquad (0\le k\le8).
\]
For $\nu\le1/2$ the summand is convex as a function of its argument.
Integrating over unit intervals centred at the integers gives
\[
 Z_k\le I_\nu:=\int_A^\infty t^{\nu-1}e^{-Lt}\,\dd t,\qquad A=33/2 .
\]
For $s=LA=0.216645$, subtracting the integral over $[0,A]$
from the complete gamma integral gives
\[
 I_{1/2}=\sqrt{\pi/L}-2\sqrt A
 \left(1-\frac{s}{3}+\frac{s^2}{10}-\frac{s^3}{42}+\cdots\right).
\]
Truncating the alternating series at degrees two and three gives
$7.892<I_{1/2}<7.895$, using $3.14159<\pi<3.1416$.
For negative $\nu$ use integration by parts in the form
\[
 I_\nu=\frac{A^\nu e^{-s}-L I_{\nu+1}}{-\nu},
 \qquad 0.8052<e^{-s}<0.8053 .
\]
The bounds for $e^{-s}$ follow from the Taylor sums of degrees
five and four. Thus each lower bound for $I_{\nu+1}$ yields an
upper bound for $I_\nu$ and conversely.

For $\nu\ge3/2$ the function $f(t)=t^{\nu-1}e^{-Lt}$ increases
and then decreases. Thus $Z_k\le\int_{16}^\infty f+\max f$.
Indeed, write each value as an integral over its positive levels.
Above each level, the number of integers in the interval is at most
its length plus one. If $t_*$ maximizes $f$, then
$f(t_*+u)\ge f(t_*)e^{-Lu}$ for $u\ge0$. Consequently
$\max f\le L\int_0^\infty f$. Subtracting a lower bound for the
integral over $[0,16]$ now yields
\[
 Z_k\le(1+L)\frac{\Gamma(\nu)}{L^\nu}
              -(1-16L)\frac{16^\nu}{\nu},
\]
where $\Gamma(\nu)$ is Euler's gamma function.

\paragraph{Evaluation.}
Use $q_0=1$ and $(l_i+1)10^{-12}$ for $1\le i\le16$ in the finite
sums, replacing $\rho^2$ by $0.98695$. The resulting bounds and
the tail estimates just obtained give the following upper limits.
\begin{center}
\small
\begin{tabular}{@{}rrrr@{}}
\toprule
$k$ & $F_k$ & $Z_k$ & $T_k^*$\\
\midrule
$-2$ & & $2.814\cdot10^{-8}$ &\\
$-1$ & & $5.605\cdot10^{-7}$ &\\
0 & 1.066624 & 0.00001165 & 1.06663\\
1 & 0.08404 & 0.000258 & 0.08416\\
2 & 0.1402 & 0.006356 & 0.1431\\
3 & 0.38627 & 0.1893 & 0.4717\\
4 & 1.939 & 7.895 & 5.481\\
5 & 15.29 & 563.1 & 267\\
6 & 156.2 & 67854 & 30411\\
7 & 1837 & 12978000 & 5785000\\
8 & 23430 & 3460300000 & 1541600000\\
\bottomrule
\end{tabular}
\end{center}
For instance $T_3^*<0.38627+0.4454\cdot0.1893+4\cdot0.000258
<0.4717$. For the only negative coefficient in \eqref{eq:momentpoly},
use $T_1^*>0.0839$ from the same finite sum with $l_i10^{-12}$
and $0.98694$ in place of the upper bounds. In particular,
\[
 \int G^3=\frac{2T_2^*+3T_1^*+T_0^*}{Y^3}<1.351,\qquad
 \int\lambda^2G^4=\frac{4T_3^*-T_1^*}{3Y^4\rho^2}<0.487 .
\]
For $d=0,1$ every coefficient is nonnegative. Applying
\eqref{eq:momentpoly} with the last column and the bounds on
$Y^{-1}$ and $\rho^{-1}$ gives the remaining entries.
\end{proof}
\section{A walk majorant at the initial parameter}\label{sec:walk}

A shortest open path cannot use three sides of a square if the
fourth side is open. At a turn there is also a second path of the
same length around the square. A random ordering of outgoing steps
allows us to charge for this tie. Keeping only these local
restrictions leads to a walk sum with three types of final steps.
The same sum controls both the susceptibility and the initial
Fourier integrals.

\begin{proposition}\label{prop:walk}
At $p_0=1/17$ we have
\[
 p_0<p_c,\qquad y_0<145,\qquad
 \Gamma(p_0)<0.487,\qquad D(p_0)<1.351 .
\]
There is a nonnegative function $F$ on $\mathbb Z^9$ with an exponential
moment such that $\tau_{p_0}(u)\le F(u)$ for every $u$.  With
\[
 m=\frac{656}{94571},\qquad a=1.05248,\qquad
 G(k)=\frac{1}{m+a\sigma(k)},
\]
it satisfies
\begin{equation}\label{walk:claim}
 0<\widehat F(k)\le G(k),\qquad
 |\partial_i\widehat F(k)|\le 1.07\,G(k)^2|\partial_i\lambda(k)|
 \quad (1\le i\le9).
\end{equation}
\end{proposition}

\subsection{Necessary conditions for a path to be selected}

For now let $p$ vary in a neighbourhood of $p_0$.  At each site choose
a uniform random ordering of its outgoing directions.  These orderings
are independent of each other and of the bonds.  For each site reached
from zero, select the lexicographically first shortest open path to it,
breaking ties by the ordering at the first vertex of divergence.
A shortest path is simple, and there are only finitely many paths of a
given length.  Consequently the sum of selection probabilities over
simple paths from zero to $u$ equals $\tau_p(u)$, including the empty
path if $u=0$.

Fix a simple path $\gamma=(x_0,\ldots,x_n)$ from zero.  A \emph{chord}
joins two of its vertices that are lattice neighbours but are
nonconsecutive along $\gamma$.  Write $C$ for the number of chords
and $C_j$ for the number whose endpoint indices differ by $j$.
Selection requires the path bonds to be open and all chords to be
closed, with probability $p^n(1-p)^C$.

For every perpendicular turn $(x_i,x_{i+1},x_{i+2})$ let $z$
be the other common neighbour of $x_i,x_{i+2}$. If $z$ is off the
path and both bonds through $z$ are open, selection requires that the
ordering at $x_i$ prefer the step towards $x_{i+1}$ to that towards
$z$. For a fixed exterior $z$ let $t_z$ count these turns.
If two open bonds from $z$ lead to path vertices whose indices differ
by at least four, the path can be shortened. Since all indices of
neighbours of $z$ have the same parity, at most two such bonds may
be open. For $k\ge2$ neighbours on the path, the probability of
the necessary conditions at $z$ is therefore at most
\[
 (1-p)^k+kp(1-p)^{k-1}+\tfrac{t_z}{2}p^2(1-p)^{k-2}.
\]
Indeed two permissible open bonds have indices differing by two,
so they determine a turn. In the rest of this section write $q=1-p^2/2$ and use $c$ for a local walk weight.
For $k\ge2$ the last display is at most
$q^{t_z}(1-p^2)^{k-1-t_z}\le q^{t_z}$.
To see this, divide by $(1-p)^{k-1}$ and expand
\[
 \left(1+p+\frac{p^2}{2(1-p)}\right)^{t_z}
 (1+p)^{k-1-t_z}
 \ge 1+(k-1)p+\frac{t_zp^2}{2(1-p)} .
\]
The case $k\le1$ is immediate. The sets of bonds at different
exterior vertices are disjoint and avoid the path and its chords.
The orderings involved at distinct exterior vertices are disjoint
as well, since a turn has a unique alternative centre.

Let $N_2$ be the total number of turns. We must account for turns
whose other centre $z$ lies on the path. At an interior path vertex
with $j$ incident chords, the list of neighbouring path indices has
$j+2$ entries. Any two that differ by two are consecutive in this
list by parity. The two actual path neighbours form one such pair
with centre $z$ itself, leaving at most $j$ pairs for which $z$ is
the other centre. At an endpoint there are at most $j$ pairs in
all. Thus at most $2C$ turn factors are missing. Multiplying our
bounds and using $r=(1-p)/q^2<1$ near $p_0$, we find
\begin{equation}\label{walk:short}
 \PP(\gamma\text{ selected})\le p^n q^{N_2} r^C
                   \le p^n q^{N_2} r^{C_3}.
\end{equation}

\subsection{Three types of final steps}

From now on $p=p_0$ unless otherwise stated. Let $F(u)$ be the sum of the weights on the
right of \eqref{walk:short} over walks to $u$ with no immediate reversal
and no four-step square, including the empty walk.  The exponent $C_3$
counts occurrences of $(v,w,-v)$ with $v\perp w$, which are precisely
the three-step chords in a walk without immediate reversals.  Thus
$F\ge\tau_{p_0}$ in space.  Put
\[
 Q=18,\qquad H=16,\qquad x=pq,\qquad s=p-x,\qquad c=1-r .
\]
Classify a nonempty walk as type 0 if it has one step or ends with
two equal steps.  For perpendicular last steps $(v,w)$ assign type 2
if the final three steps are $(-w,v,w)$, and type 1 otherwise.
The extension matrix in this order is
\[
 A_*=\begin{pmatrix}
 p & Hx & 0\\
 p & (H-1)x & rx\\
 p & (H-1)x & 0
 \end{pmatrix}.
\]
Indeed, after $(v,w)$ only the extension $-v$ makes a three-step
chord.  It receives weight $rx$ in type 1 and closes a forbidden
square in type 2.  Every straight extension has weight $p$.

For $m$ as in Proposition~\ref{prop:walk}, substitution gives
$w=\mathbf 1+A_*w$ with positive entries
\[
 w_0=\frac{1/m-1}{Qp},\qquad
 w_1=\frac{(1-p)w_0-1}{Hx},\qquad w_2=\frac{w_1}{1+rx}.
\]
Thus $A_*w\le\rho w$ for some $\rho<1$.  The sum of weights at
length $n\ge1$ equals $Qp(A_*^{n-1}\mathbf 1)_0$, so $F$ has an
exponential moment and $\widehat F(0)=1+Qp w_0=1/m$.

It follows that $y_0\le1/m<145$. By continuity the strict
inequality $A_*w<w$ persists with the same vector at some
$p>p_0$, with entries of the matrix evaluated at that parameter.
Inequality~\eqref{walk:short} therefore gives finite susceptibility
there as well. In particular $p_0<p_c$.

\subsection{The Fourier transform of the walk sum}

Let $v,w$ range over signed coordinate vectors and put
$z_v=e^{ik\cdot v}$.  Write $f_v,U_{vw},V_{vw}$ for the weighted
Fourier sums of walks ending with $v$, $(v,w)$ and $(v,w,-v)$,
respectively, using $v\perp w$ for the last two.  Appending $w$
after $v$ gives
\begin{equation}\label{walk:uv}
 \begin{aligned}
 U_{vw}&=xz_w(f_v-cU_{-w,v}-rV_{-v,-w}),\\
 V_{vw}&=rxz_{-v}(U_{vw}-V_{-w,v}).
 \end{aligned}
\end{equation}
In the first line the suffix $(-w,v)$ incurs the chord penalty.
If the suffix is $(-v,-w,v)$, the new step closes a square and the
two subtractions add to one.  The second line excludes the square
when appending $-v$.  Since $\widehat F=1+\sum_v f_v$, summing
over penultimate directions, including the straight continuation and
the one-step walk, yields
\begin{equation}\label{walk:f}
 \begin{aligned}
 f_v&=z_v(P+s f_v-x f_{-v}-xE_v),\qquad P=x\widehat F+s,\\
 E_v&=\sum_{w\perp v}(cU_{-v,w}+rV_{-w,-v}).
 \end{aligned}
\end{equation}

To separate the input $P$, first solve \eqref{walk:uv}--\eqref{walk:f}
with $P$ replaced by one.  In this system write
$f_v=z_v g_v$, $U_{vw}=xz_vz_w h_{vw}$ and
$V_{vw}=rx^2z_w i_{vw}$.  The equations become
\begin{align*}
 g_v&=1+s z_vg_v-xz_{-v}g_{-v}
 -\sum_{w\perp v}
  \big(c x^2 z_{-v}z_w h_{-v,w}+r^2x^3 z_{-v}i_{-w,-v}\big),\\
 h_{vw}&=g_v-cx z_{-w}h_{-w,v}-r^2x^2 z_{-w}z_{-v}i_{-v,-w},\\
 i_{vw}&=h_{vw}-rxz_{-w}i_{-w,v}.
\end{align*}
To bound the series obtained by iteration, take absolute values of
the coefficients and replace each phase factor by a variable $t$.
Since $s+x=p$, the three majorant sums satisfy
\begin{align*}
 U&=1+ptU+Hcx^2t^2 V+Hr^2x^3t W,\\
 V&=U+cxtV+r^2x^2t^2 W,\qquad
 W=V+rxtW .
\end{align*}
In terms of the polynomials
\begin{align*}
 A_1&=1-rxt,\qquad B_1=(1-cxt)A_1-r^2x^2t^2,\\
 C_1&=(1-pt)B_1-Hcx^2t^2 A_1-Hr^2x^3t,
\end{align*}
the solution is $(U,V,W)=(B_1,A_1,1)/C_1$.  All three polynomials
are positive at one by substitution and hence in a neighbourhood of
one.  For the nonnegative coefficient matrix $K$ of this system and
$u=(U,V,W)^{\mathsf T}$,
\[
 u-K^3u=(\mathrm{Id}+K+K^2)(1,0,0)^{\mathsf T}>0
\]
componentwise.  This proves geometric convergence in the weighted
supremum norm, also at some $t>1$.  The full system is dominated
entry by entry on vectors constant within each of the three types,
so its Neumann series converges absolutely and the solution is unique.

Define $\mathcal R=\sum_v z_v g_v$.  Returning to the original
input multiplies the solution by $P$, and therefore
\[
 \widehat F=1+(x\widehat F+s)\mathcal R,\qquad
 \mathcal R(0)=\frac{1-m}{x+sm}.
\]
By symmetry $\mathcal R$ is real and invariant under signed
permutations.  To exhibit its main term, put
$z=1+s^2-x^2$ and $d_v=z-2s\cos(k\cdot v)$.
The pair of equations \eqref{walk:f} for opposite directions at
unit input has determinant $d_v$ and numerator
$(z_v-s)(1-xE_v)-x(1-xE_{-v})$ for $f_v$.  Summing gives
\begin{align}
 \mathcal R&=\mathcal R_b-\Delta,\qquad
 \mathcal R_b=\sum_v\frac{z_v-p}{d_v},\nonumber\\
 \Delta&=\sum_v\sum_{w\perp v}\frac{1-pz_{-v}}{d_v}
   \big(cx^2 z_w h_{-v,w}+r^2x^3 i_{-w,-v}\big).
 \label{walk:delta}
\end{align}

\subsection{Bounds on the symbol and its first derivatives}

For $-1\le u\le1$ the elementary identity
\[
 \frac{1-p}{z-2s}-\frac{u-p}{z-2su}
 =\frac{(1-u)(z-2sp)}{(z-2s)(z-2su)}
\]
controls each opposite pair in $\mathcal R_b$.  It and direct
differentiation give
\begin{align*}
 \mathcal R_b(0)-\mathcal R_b(k)&\ge \ell\,\sigma(k),
 &\ell&=\frac{Q(z-2sp)}{(z-2s)(z+2s)},\\
 |\partial_i\mathcal R_b(k)|&\le \ell_+|\partial_i\lambda(k)|,
 &\ell_+&=\frac{Q(z-2sp)}{(z-2s)^2}.
\end{align*}

Expand $1/d_v$ geometrically in $s(z_v+z_{-v})/z$.
In \eqref{walk:delta} the sum of absolute coefficients of terms
with $n$ phases is bounded by $[t^n]L(t)$, where
\[
 L(t)=QH\,\frac{1+pt}{z-2st}\big(cx^2t V(t)+r^2x^3 W(t)\big),
 \qquad \eta=L'(1)+L''(1).
\]
This series converges at some $t>1$.  A product of $n$ phases
has displacement $a'\in\mathbb Z^9$ with $|a'|_2\le n$.  Average
the product over signed permutations, using invariance of $\Delta$.
Averaging signs replaces the exponential by a product of cosines.
Telescoping the product and using
$1-\cos(bu)\le b^2(1-\cos u)$ for integer $b$ bounds its difference
from one, after averaging permutations, by $|a'|_2^2\sigma(k)$.
Likewise $|\sin(bu)|\le |b||\sin u|$ bounds the absolute derivative
in coordinate $i$ by $|a'|_2^2|\sin k_i|/9$ after averaging.
Since $\sum_n n^2[t^n]L(t)=\eta$, we have
\[
 |\Delta(k)-\Delta(0)|\le\eta\sigma(k),\qquad
 |\partial_i\Delta(k)|\le\eta|\partial_i\lambda(k)|.
\]

We spell out the arithmetic behind the derivative estimate. Put
$x=577/9826$, $s=1/9826$ and $r=314432/332929$, as obtained at
$p_0=1/17$. With $A_1,C_1$ as above, write $L=N/P$ where
\[
 N=QH(1+pt)(cx^2tA_1+r^2x^3),\qquad P=(z-2st)C_1 .
\]
For any of these functions denote its coefficient of $(t-1)^j$ by
a subscript $[j]$. Polynomial multiplication and the recursion
\[
 L_{[j]}=\frac{N_{[j]}-\sum_{i=1}^j P_{[i]} L_{[j-i]}}{P_{[0]}}
 \quad (0\le j\le2)
\]
give $0<L_{[0]}<0.126124$, $0<L_{[1]}<0.084334$ and
$0<L_{[2]}<0.011782$. Hence $\eta=L_{[1]}+2L_{[2]}<0.1079$.
We obtain the rational bounds
\begin{align*}
 \ell&>18.06206,&
 s\left(\frac{Q(1+p)}{z-2s}+L(1)\right)&<0.002,\\
 a_*:=\frac{x(\ell-\eta)}{1+s\mathcal R(0)}&>a,&
 \frac{p(\ell_++\eta)}{(1+s\mathcal R(0))^2}&<1.07 .
\end{align*}
Here we used $16.91113<\mathcal R(0)<16.91114$ and
$\ell_+<18.06945$.
The bound on $s$ times the majorant for $|\mathcal R|$ gives
$1+s\mathcal R(k)>0$.  Moreover,
$\mathcal R(0)-\mathcal R(k)\ge(\ell-\eta)\sigma(k)$, hence
\[
 1-x\mathcal R(k)
 \ge (1+s\mathcal R(0))(m+a_*\sigma(k))>0 .
\]
Consequently
\[
 0<\widehat F(k)=\frac{1+s\mathcal R(k)}{1-x\mathcal R(k)}
 \le\frac{1}{m+a_*\sigma(k)}\le G(k).
\]
The derivative in coordinate $i$ of this quotient is
$p\,\partial_i\mathcal R/(1-x\mathcal R)^2$, proving
\eqref{walk:claim}.

\subsection{Evaluation of the two convolutions}

We apply $\tau_{p_0}\le F$ to each factor of the convolutions in
space before using Fourier inversion.  In particular,
$\Gamma(p_0)\le\int\lambda^2\widehat F^4$ and
$D(p_0)\le\int\widehat F^3$.
Since $0<\widehat F\le G$, the two inequalities now follow from
Lemma~\ref{lem:integrals}. This proves Proposition~\ref{prop:walk}.
\section{Initial estimates from simple detours}\label{sec:start}

In this section we fix $p=p_0=1/17$ and write $y=y_0$ and
$\tau=\tau_{p_0}$. Proposition~\ref{prop:walk} ensures that $y$ is finite.
Let $e$ be a neighbour of the origin and let $H$ be the lattice with
the edge $\{0,e\}$ removed. A \emph{detour} is a simple path $\gamma$
from $0$ to $e$ in $H$. Write $n=n(\gamma)$ for its length and put
\[
 (B_0,L_0,Z_0)=
 \sum_{\gamma}p^n\left(1,n,\binom n2\right).
\]
These sums are independent of the choice of $e$.

\begin{proposition}\label{prop:start}
The detour sums satisfy
\[
 B_0\le 0.004347,\qquad
 L_0\le 0.01725,\qquad
 Z_0\le 0.0409 .
\]
The initial susceptibility, rate and Fourier transform satisfy
\begin{equation}\label{start:basic}
 y_0\ge 90,\qquad R(t_0)\ge 0.780,\qquad
 h(0,k)\le \frac{1}{1+93.5\,\sigma(k)} .
\end{equation}
\end{proposition}

The proof uses the deletion, surplus and root identities of
Graham~\cite[Appendices A--C]{Graham}. We give the details in degree
eighteen. The factors $n$ and $\binom n2$ have a probabilistic meaning.
Deleting the first cluster from an independent configuration marks a
vertex of a detour. Estimating the size of the first cluster introduces
a second vertex on the portion preceding that mark. To control Fourier
modes we will also estimate the squared distance of a marked vertex
from the origin.

\subsection{Counting the detours}

Set $Q=18$ and $b=Q-1$. For $0<x<p$, let $G_x(u)$ sum $x^n$ over
nonbacktracking walks of length $n$ from $0$ to $u$, including the
empty walk. The first three Fourier coefficients in the length
variable are $1$, $Q\lambda$ and $(Q\lambda)^2-Q$. For $n\ge3$,
extending a walk of length $n-1$ by one step gives the recurrence
\[
 g_n=Q\lambda g_{n-1}-b g_{n-2},
 \qquad g_n=[x^n]\widehat G_x .
\]
Indeed a forbidden last reversal is obtained by taking a walk of
length $n-2$ and appending a permissible step followed by its inverse.
Consequently
\begin{equation}\label{start:nbw}
 \widehat G_x=\frac{1-x^2}{1+bx^2-Qx\lambda}.
\end{equation}
Let $A(x)=G_x(e)-x$. By symmetry $G_x(e)=\int\lambda\widehat G_x$.
Expansion of \eqref{start:nbw} gives
\begin{equation}\label{start:A}
 A(x)=\sum_{i\ge1} f_i(x)q_i-x,\qquad
 f_i(x)=\frac{1-x^2}{Qx}
       \left(\frac{Qx}{1+bx^2}\right)^{2i}.
\end{equation}

Closing a detour by the edge from $e$ to $0$ produces a closed walk
with no reversal even across the join of the last and first steps.
Let $N_m$ count closed nonbacktracking walks of length $m$ rooted at
zero, and $c_m$ those with this extra condition. For $m>0$ we have
\begin{equation}\label{start:core}
 c_m=N_m-(b-1)\sum_{1\le j<m/2}N_{m-2j}.
\end{equation}
To see this, strip matching first and reversed last steps until
the remaining walk is cyclically nonbacktracking. The core is
nonempty since an empty core would require an immediate reversal.
For each core, a stripped portion of length $j>0$ on one side
has $(b-1)b^{j-1}$ choices. Choose the step adjacent to the core
first, avoiding its two incident steps, then extend without reversing.
Translate the resulting walk to its prescribed root. Thus
\[
 \sum_{m\ge1}N_mx^m
 =\frac{1-x^2}{1-bx^2}\sum_{m\ge1}c_mx^m .
\]
This proves \eqref{start:core} by inversion. Also
$G_x(0)-1=Qx A(x)/(1+bx^2)$ by \eqref{start:nbw}.
Specifying the last direction divides the cyclic count by $Q$, so
\begin{equation}\label{start:cyclic}
 \sum_{n\ge3}\frac{c_{n+1}}{Q}x^n=U(x)A(x),
 \qquad U(x)=\frac{1-bx^2}{(1+bx^2)(1-x^2)} .
\end{equation}

\subsection{Removing walks made of two cycles}

The series in \eqref{start:cyclic} includes closed walks with a repeated
vertex other than the prescribed return. We can remove a useful family
of these walks by counting two simple cycles meeting at just one vertex.
One cycle will always be a square.

Let $s_m$ be the number of oriented simple cycles of length $m$
starting at zero. A cyclically nonbacktracking walk of length $m$
which is not simple has two equal vertices at distinct cyclic indices.
Cutting there gives two closed nonbacktracking walks of lengths
$j$ and $m-j$, both at least four. For each $j$ the cut can start at
$m$ indices. Counting both orders of the two indices, we obtain
\[
 \frac{s_m}{Q}\ge \ell_m:=
 \frac{1}{Q}\left(c_m-\frac m2\sum_{j=4}^{m-4} N_j N_{m-j}\right).
\]
Indeed the two increment sequences and the starting index determine
the original walk by translation. The walks after cutting need only
be nonbacktracking away from the cut.

For $m\in\{4,6,8,10,12\}$, fix a simple $m$-cycle. A square based at zero has successive
vertices $0,u,u+w,w,0$ for perpendicular unit vectors $u,w$.
By parity, at most $m/2$ neighbours of zero occur on the fixed
cycle. Among the remaining neighbours choose $u,w$ in order.
With $r_m=18-m/2$ this gives at least $r_m(r_m-2)$ choices,
since after choosing $u$ we exclude at most $u$ and $-u$.
There are at most $m/2-1$ possible nonzero vertices of the cycle
at even indices, each ruling out at most two ordered pairs by the
condition on $u+w$. We can therefore use
\[
 k_m=r_m(r_m-2)-(m-2)
\]
as a lower bound on the number of squares meeting the cycle only at
zero. For $m=4$ use the sharper value $k_4=226$. The two forbidden
neighbours then lie on distinct axes, leaving $16\cdot15-14$ ordered
perpendicular pairs. None gives the diagonal of the first square.

Concatenate the cycle and square at zero, choose any of the $m+4$
starting indices, and translate back to the origin. The result has
no reversal, even across the join, and has just one repeated vertex
among its cyclic indices. The two visits to this vertex determine
the two blocks. Their lengths distinguish the first block if $m>4$,
and if $m=4$ there are two possible choices. By symmetry, specifying
the last direction divides the count by $Q$. Thus the coefficient
of $x^{m+3}$ in \eqref{start:cyclic} overcounts the simple detours by
at least
\[
 d_{m+3}=\frac{(m+4)\ell_m k_m}{1+\mathbf1_{\{m=4\}}}.
\]
We use only the following five values.
\begin{center}
\small
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$m$ & $N_m/Q$ & $c_m/Q$ & $\ell_m$ & $k_m$ & $d_{m+3}$\\
\midrule
 4 & 16 & 16 & 16 & 226 & 14\,464\\
 6 & 1\,200 & 944 & 944 & 191 & 1\,803\,040\\
 8 & 121\,584 & 102\,128 & 83\,696 & 162 & 162\,705\,024\\
10 & 14\,657\,440 & 12\,692\,640 & 9\,236\,640 & 135 & 17\,457\,249\,600\\
12 & 2\,013\,576\,160 & 1\,777\,092\,320 & 1\,201\,378\,016 & 110 & 2\,114\,425\,308\,160\\
\bottomrule
\end{tabular}
\end{center}
For the first two columns of counts, integrate \eqref{start:nbw}
and use \eqref{start:core}. More explicitly, put
$r_i^*=Q^{2i}q_i$, the number of returns in $2i$ steps. The values of
$r_0^*,\ldots,r_6^*$ are
\[
 1,\quad18,\quad918,\quad73\,620,\quad7\,792\,470,\quad
 999\,283\,068,\quad147\,563\,170\,524 .
\]
Expanding the denominator in \eqref{start:nbw} gives
$N_{2i}=b_i-b_{i-1}$ for $i\ge1$, with
\[
 b_i=\sum_{j=0}^i\binom{2i-j}{j}(-b)^j r_{i-j}^*.
\]
No enumeration of long simple paths is needed.

\subsection{Three moments from a single expansion}

Put $\mathcal M=\{4,6,8,10,12\}$ and $E(x)=\sum_{m\in\mathcal M}d_{m+3}x^{m+3}$. The detour
generating function is bounded coefficient by coefficient by
$U(x)A(x)-E(x)$. The required moments are therefore bounded by the
first three coefficients of
\[
 U(p(1+z))A(p(1+z))-E(p(1+z))
\]
at $z=0$, with derivatives taken from the left. For $x=p(1+z)$,
\[
 U(x)f_i(x)=
 \frac{1-bx^2}{Qx(1+bx^2)}
       \left(\frac{Qx}{1+bx^2}\right)^{2i}.
\]
Expanding at zero through order two, the coefficient of $z^j$
is $(68/81)P_j(i)$, where
\[
 P_0(t)=1,\qquad P_1(t)=\frac{16t}{9}-\frac{89}{72},\qquad
 P_2(t)=\frac{128t^2}{81}-\frac{89t}{27}+\frac{1483}{1296}.
\]
The coefficients of $xU(x)$ in the same variable are
\[
 (u_0,u_1,u_2)=
 \left(\frac{17}{324},\frac{629}{15552},-\frac{112489}{6718464}\right).
\]
On $1/Q\le x\le p$, the ratio raised to $2i$ is at most one,
and derivatives of order at most two of $U(x)f_i(x)$ are bounded
by a constant times $i^2$. Lemma~\ref{lem:returns} permits termwise
differentiation up to the endpoint. Hence for $j=0,1,2$,
\begin{equation}\label{start:moment}
 \sum_{\gamma}\binom{n(\gamma)}{j}p^{n(\gamma)}
 \le \frac{68}{81}\sum_{i\ge1}P_j(i)q_i-u_j-e_j,
 \qquad e_j=\sum_{m\in\mathcal M}
  \binom{m+3}{j}d_{m+3}p^{m+3}.
\end{equation}

We give the short arithmetic bounds explicitly. Include
$P_3(t)=t(2t+1)$ for the displacement estimate below. Set
$F_j=\sum_{i=1}^{16}P_j(i)q_i$ and $T_j=\sum_{i>16}P_j(i)q_i$.
Each $P_j(t)t^{-9/2}$ is positive and convex for $t\ge16$.
For the two polynomials with a negative coefficient this follows
by differentiating twice and observing that the term of highest
degree in $P_j$ alone dominates the negative contribution there.
By Lemma~\ref{lem:returns} and the midpoint inequality on each
interval $[i-1/2,i+1/2]$, with $a=33/2$,
\[
 T_j\le0.46\int_a^\infty P_j(t)t^{-9/2}\,\dd t
 =0.46\,a^{-1/2}
   \sum_{r=0}^{2}\frac{[t^r]P_j(t)}{7/2-r}\,a^{r-3}.
\]
Using $a^{-1/2}<0.2462$ and the first sixteen return probabilities
in Section~\ref{sec:returns} gives the following bounds. For $F_j$
use $q_1=1/18$ exactly and the upper endpoints of the tabulated
intervals for $2\le i\le16$, where all four polynomials are positive.
\begin{center}
\small
\begin{tabular}{@{}rrrr@{}}
\toprule
$j$ & upper bound on $10^8 F_j$ & upper bound on $10^8 T_j$
 & lower bound on $10^8 e_j$\\
\midrule
0 & 6\,773\,944 & 721 & 5\,770\\
1 & 6\,899\,392 & 28\,691 & 46\,979\\
2 & 2\,416\,180 & 669\,072 & 176\,373\\
3 & 37\,678\,807 & 931\,808 & \multicolumn{1}{c}{--}\\
\bottomrule
\end{tabular}
\end{center}
Substitution into \eqref{start:moment} gives
\begin{equation}\label{start:fine}
 B_0\le\overline B=0.004347,\qquad
 L_0\le\overline L=0.01725,\qquad
 Z_0\le\overline Z=0.0409 .
\end{equation}

\subsection{Cluster sizes under ordered deletion}

Recall from Section~\ref{sec:rate} the quantities
\[
 K=C_H(0),\qquad V=\frac{\mathbb E|K|}{y},\qquad
 M=\frac{\mathbb E[|K|\mathbf 1_{\{e\in K\}}]}{y},\qquad
 V=\frac{1+pM}{1+p}.
\]
Put $W=2V-1$. If two distinct incident edges are deleted at a vertex,
its expected cluster size is at most $Wy$. In a common configuration,
a target lost on removing one incident edge cannot also be lost on
removing the other separately. Otherwise every simple path from the
vertex to the target would use both edges. The two single-deletion
losses are thus disjoint and each is contained in the joint loss.
This argument also gives a bound for each individual target. Further
deletions can only decrease the connection probabilities.

When the edges of a prescribed path are conditioned open, every
vertex of its cluster is reachable from some path vertex without using
any of the path edges. Indeed one can take the last departure from the
path. The remaining edges have their original product law. For a
detour in $H$, removing its edges leaves at least two missing incident
edges at every path vertex, including the endpoints. The path union
bound therefore gives
\begin{equation}\label{start:M}
 M\le \sum_\gamma p^n(n+1)W=W(B_0+L_0).
\end{equation}

For a graph $G$ write $f_G(u)=\mathbb E|C_G(u)|$. The deletion
loss in \eqref{eq:delrate} is
\[
 D_{\rm del}=y^{-2}\mathbb E\!\left[
 |K|\mathbf 1_{\{e\notin K\}}\big(f_H(e)-f_{H\setminus K}(e)\big)
 \right].
\]
On $e\notin K$, choose a rooted open spanning tree of $K$ and
delete the vertices of $K$ in parent-first order from an independent
sample on $H$. If $A$ is the set already deleted just before removing
$z$, then
\begin{equation}\label{start:one}
 f_{H\setminus A}(e)-f_{H\setminus(A\cup\{z\})}(e)
 \le Wy\,\mathbb P_{H\setminus A}(e\leftrightarrow z).
\end{equation}
To prove this, reveal the cluster $F$ of $e$ with $A$ and $z$ absent.
Upon restoring $z$, new sites are gained precisely when there is an
open edge from $F$ to $z$. In that event the added sites are the
cluster of $z$ in the graph off $A\cup F$. Conditional on $F$, the
edges from $F$ to $z$ are independent of the edges of this latter
graph. When contact is possible, $z$ lacks at least one edge to $F$
in the latter graph and another to its deleted parent. At the root
the missing edge $\{0,e\}$ replaces the parent edge and is distinct
from any possible contact. This proves \eqref{start:one}.

Each simple path witnessing the connection in \eqref{start:one}
avoids the strict ancestors of $z$. Its reversal, appended to the
tree path from $0$ to $z$, is a detour with a split at position
$i$, where $0\le i<n$. For each such split the fresh suffix costs
$p^{n-i}$. In the first sample retain only the condition that the
prefix is open, of probability $p^i$. The conditional expectation
of $|K|$ is at most $y(iW+V)$ by the last-departure bound. The last
prefix vertex has at least one missing edge after removing the path
edges, also for $i=0$. Each detour and split specify the two pieces
uniquely. Summing \eqref{start:one} proves
\begin{equation}\label{start:loss}
 D_{\rm del}\le W\sum_\gamma p^n\sum_{i=0}^{n-1}(iW+V)
            = W^2Z_0+WV L_0 .
\end{equation}

\subsection{Surplus edges and the initial rate}

For $C=C(0)$ let $N_C$ be the number of open edges of $C$ and let
$\Xi=N_C-|C|+1$ be its surplus. Count each edge in its positive
coordinate direction. Translating its initial vertex to the origin,
the sum over the original root counts the size of the cluster
containing the edge. Conditional on the edge being open, that
cluster is the union of the two endpoint clusters with the edge
removed. The intersection has expected size $My$. Therefore
\[
 \mathbb E N_C=9py(2V-M),\qquad
 \frac1y=\frac8{17}M+\frac{\mathbb E\Xi}{y}.
\]
The last equality uses $p=1/17$ and the formula for $V$.

Each edge outside a spanning tree gives a distinct simple open cycle,
so $\Xi$ is bounded by the number of such cycles in $C$. Count each
cycle of length $n+1$ at each of its edges with weight $1/(n+1)$.
Translate the marked edge as before. The other edges form a detour
and the probability that the entire cycle is open is $p^{n+1}$.
Given this event, deleting all the cycle edges in the last-departure
bound gives an expected cluster size at most $(n+1)Wy$. Thus
\begin{equation}\label{start:surplus}
 \frac{\mathbb E\Xi}{y}\le9pWB_0,\qquad
 \frac1y\le \frac{8M+9WB_0}{17}.
\end{equation}
All counts here are sums of nonnegative terms, so the exchanges of
summation and expectation are valid by Tonelli's theorem.

Set $s=\overline B+\overline L$ and
\[
 m_*=\frac{(1-p)s}{1+p-2ps},\qquad
 V_*=\frac{1+pm_*}{1+p},\qquad W_*=2V_*-1 .
\]
Solving \eqref{start:M} gives $M\le m_*$, hence $V\le V_*$ and
$W\le W_*$. The product $V(V-M)$ equals
$[1-(1-p)M-pM^2]/(1+p)^2$ and decreases with $M$. Using
\eqref{eq:delrate}, \eqref{start:loss} and \eqref{start:surplus}
now gives, by rational substitution from \eqref{start:fine},
\begin{align*}
 y_0&\ge \frac{17}{8m_*+9W_*\overline B}>90.03,\\
 R(t_0)&\ge(1-p)\left[V_*(V_*-m_*)-
 W_*(W_*\overline Z+V_*\overline L)\right]>0.78004.
\end{align*}

\subsection{A squared displacement on a detour}

For the Fourier bound we need
\begin{equation}\label{start:distance}
 D_*=\sum_\gamma p^n\sum_{u\in\gamma}|u|_2^2 <0.049 .
\end{equation}
Close each detour with the edge from $e$ to $0$, let $e$ vary over
the $Q$ neighbours, and mark a vertex $u\ne0$ of the resulting
oriented cycle. The two arcs from $0$ to $u$, taken in order starting
with the arc following the orientation, are nonempty nonbacktracking
walks. The ordered pair determines the cycle and its mark.
No pair consisting of the same single step twice is obtained. With
$G_p(u)=\lim_{x\uparrow p}G_x(u)$, this gives
\[
 QpD_*\le\sum_{u\ne0}|u|_2^2G_p(u)^2-Qp^2 .
\]
For $0<x<p$ write $\widehat G_x=a_x/(1-r_x\lambda)$ as in
\eqref{start:nbw}, with $a_x=(1-x^2)/(1+bx^2)$ and
$r_x=Qx/(1+bx^2)$. Parseval's identity and integration by parts
on the torus yield
\begin{align*}
 \sum_u |u|_2^2G_x(u)^2
 &=a_x^2r_x^2\int\frac{|\nabla\lambda|^2}{(1-r_x\lambda)^4}
 =\frac{a_x^2r_x}{3}\int\frac{\lambda}{(1-r_x\lambda)^3}\\
 &=\frac{a_x^2}{3}\sum_{i\ge1}i(2i+1)r_x^{2i}q_i .
\end{align*}
Indeed $\Delta\lambda=-\lambda$ and the integral of the divergence
of $(1-r_x\lambda)^{-3}\nabla\lambda$ vanishes. As $x\uparrow p$,
the left side increases and the series on the right increases because
$r_x\uparrow1$. Also $a_x\to16/17$. The last
row of the preceding moment table bounds the limiting sum. Therefore
\[
 D_*\le
 \frac{1}{Qp}\left[
 \frac{(16/17)^2}{3}\,\frac{37\,678\,807+931\,808}{10^8}
 -Qp^2\right]<0.049 .
\]

\subsection{The equation at the origin}

Delete the origin and consider the random clusters $A$ meeting its
neighbour set. Write $s(A)$ for the number of neighbours in $A$ and
$g(j)=1-(1-p)^j$. For $x\ne0$, write $s_x$ for the number of
neighbours in the cluster of $x$, possibly zero. Define
\[
 \nu(x)=Qp(J*\tau-\tau)(x)\quad(x\ne0),\qquad \nu(0)=0 .
\]
The root equation of Graham~\cite[Appendix C]{Graham} here takes the form
\begin{equation}\label{start:root}
 \nu(x)=\mathbb E a(s_x)+
 \mathbb E\sum_A p\,s(A)\big(g(s(A))-p\big)
               \tau^{\setminus A}(0,x),
 \quad x\ne0 ,
\end{equation}
where $a(j)=pj-g(j)-p^2(j-1)g(j)$. In this formula
$\tau^{\setminus A}(0,x)$ is a connection probability in a fresh
configuration with the sites of $A$ deleted, taken as zero for $x\in A$.

For completeness, conditional on the partition off zero, the edges
from zero hit distinct clusters independently, with hit probabilities
$g(s(A))$. The conditional expected number of neighbours connected to
$x$ in the restored graph is
\[
 s_x+g(s_x)\sum_{A\not\ni x}s(A)g(s(A)).
\]
Multiply by $p$, split $g(s(A))$ as $p+(g(s(A))-p)$ and subtract
$Qp\,g(s_x)$. The terms involving only $s_x$ give $a(s_x)$ since
$Qp=1+(Q-1)p^2$. For each remaining term one may expose the single
cluster $A$ by rooting it at its first neighbour in a fixed ordering
of the neighbours. Whether this is its first neighbour is determined
by $A$ itself. Given $A$, the graph off $A\cup\{0\}$ and the edges
at zero are fresh. If $x\notin A$, a simple path from $0$ to $x$
cannot visit $A$, whose boundary edges off zero are closed. Hence
the conditional mean of $\mathbf1_{\{x\notin A\}}g(s_x)$ is
$\tau^{\setminus A}(0,x)$. This proves \eqref{start:root}.

We use the bounds, for $0\le j\le Q$,
\begin{equation}\label{start:pair}
 a(j)\le\binom j2 p^2(1-p)^2,\qquad
 pj(g(j)-p)\le 2\binom j2 p^2(1-p).
\end{equation}
For the first, $a(0)=a(1)=0$ and the second forward difference at
$j$ is $(1-p)^j[p^2(1-p)^2+jp^4]$. It decreases with $j$ since
$p\le1/2$. Summing twice gives the bound. The second follows for
$j\ge1$ from $g(j)-p=(1-p)[1-(1-p)^{j-1}]$ and also holds at zero.

\subsection{Fourier cost of two incident deletions}

For a summable function $f$ define
$\mathcal W_k(f)=\sum_x(1-\cos(k\cdot x))f(x)$.
In the rest of the section let $h=h(0,k)$ and $\sigma=\sigma(k)$.
The value of $\nu$ at the origin has no effect on this functional, so
\begin{equation}\label{start:W}
 \mathcal W_k(\nu)=Qpy\,\sigma h .
\end{equation}
An overline denotes averaging $k$ over signed coordinate permutations.
For $\tau_u(x)=\tau(x-u)$ we have
\[
 y(1-h)\le \overline{\mathcal W_k(\tau_u)}
     \le y\big(1-h+h\sigma|u|_2^2\big).
\]
Indeed $\mathcal W_k(\tau_u)=y(1-h\cos(k\cdot u))$ and $h\ge0$.
Averaging signs turns the cosine into a product of cosines.
Telescoping that product and using $1-\cos(jt)\le j^2(1-\cos t)$
before permuting the axes gives the upper bound.

Write $\tau_u^-$ for the connection function from $u$ after deleting
two specified incident edges. For one of these edges $\{u,w\}$,
let $\xi_w$ be the probability that $w$ reaches the target and $u$
is disconnected from $w$ in the single-edge-deleted graph. Write
$\zeta$ for the probability that both roots reach the target there.
Restoring the edge gives
\[
 (1-p^2)\xi_w=\tau_w-p\tau_u-(1-p)\zeta .
\]
The loss from this deletion is $p\xi_w$. By the disjointness of
the two single-deletion losses proved above,
$\tau_u^-\le\tau_u-p\sum_w\xi_w$, with the sum over the two opposite
endpoints. To bound $\zeta$, use a union bound over open simple
detours from $u$ to $w$ and apply the last-departure bound at each
of their vertices. The estimate for translates and the inequality
$|u+v|_2^2\le2|u|_2^2+2|v|_2^2$ give
\[
 \overline{\mathcal W_k(\zeta)}
 \le y\left[(B_0+L_0)(1-h)
     +2h\sigma\big((B_0+L_0)|u|_2^2+D_*\big)\right].
\]
Use the lower estimate on the translates $\tau_w$ and the upper
estimates on the remaining terms. We obtain
\begin{equation}\label{start:two}
 \overline{\mathcal W_k(\tau_u^-)}
 \le y\left[c_0(1-h)+ h\sigma(d_0|u|_2^2+d_1)\right],
\end{equation}
where
\[
 c_0=1-\frac{2p}{1+p}+\frac{2p(B_0+L_0)}{1+p},
 \quad d_0=1+\frac{2p^2}{1-p^2}+\frac{4p(B_0+L_0)}{1+p},
 \quad d_1=\frac{4pD_*}{1+p}.
\]

\subsection{Summing over cycles through the origin}

Apply \eqref{start:pair} in \eqref{start:root}. Each binomial
coefficient counts unordered pairs of distinct neighbours connected
off zero. For a fixed pair, take a union bound over all simple paths
joining them off zero. Such a path $\pi$ has $n-1$ edges and $n$
vertices for some $n\ge3$. Adding its two edges to the origin
produces a simple cycle. We describe separately the two terms of
\eqref{start:root} after applying $\mathcal W_k$ and averaging.

For the first term the target $x$ must be in the cluster of $\pi$
off zero. Conditional on $\pi$ being open, take the last vertex $u$
of $\pi$ on a path to $x$. The suffix uses no edge of $\pi$ and
avoids zero. At an interior $u$ the two incident path edges are
therefore absent, and at an endpoint the missing edge to zero and
one path edge are absent. The cost for each $u\in\pi$ is bounded
by \eqref{start:two}. Thus the total contribution from $\pi$ is
at most
\[
 p^{n-1}p^2(1-p)^2\,y
 \left[n c_0(1-h)+h\sigma
 \left(d_0\sum_{u\in\pi}|u|_2^2+n d_1\right)\right].
\]
For the second term the two neighbours belong to $A$. In the
fresh graph with $A$ removed, the origin lacks both edges to them.
The bound \eqref{start:two} at $u=0$ is independent of the rest
of $A$, so the same path union bound gives at most
\[
 p^{n-1}2p^2(1-p)\,y\left[c_0(1-h)+h\sigma d_1\right].
\]

Each unoriented cycle through zero arises once from an unordered
pair and its joining path. It arises twice from detours when the
endpoint ranges over the $18$ neighbours, according to which edge
at zero closes the cycle. The squared-distance sum is the same in
both orientations. Thus the two prefactors after extracting $p^n y$
and summing over a fixed detour family are
$A_0=9p(1-p)^2$ and $A_1=18p(1-p)$. With $m=A_0L_0+A_1B_0$,
\eqref{start:W} gives
\[
 Qp\sigma h\le m c_0(1-h)+(A_0d_0D_*+m d_1)h\sigma .
\]
Using $B_0\le0.004347$, $L_0\le0.01725$ and
$D_*<0.049$ gives
\[
 \frac{Qp-A_0d_0D_*-m d_1}{m c_0}>93.5 .
\]
Rearranging proves the last assertion of
Proposition~\ref{prop:start}.
\section*{Use of artificial intelligence}
ChatGPT (OpenAI) assisted with the literature search, the analysis of the
proof, exploratory numerical checks and manuscript
preparation. The numerical estimates in the proof follow from the
formulas and inequalities given in the text.


\clearpage
\begin{thebibliography}{99}
\bibitem{AN}
M. Aizenman and C. M. Newman.
Tree graph inequalities and critical behavior in percolation models.
\emph{J. Stat. Phys.} \textbf{36} (1984), 107--143.

\bibitem{BP}
T. Bai and Y. Peres.
The two-point function for nearest-neighbor bond percolation in
dimensions $d\ge7$. Preprint, 29 December 2026.
\href{https://hexagonmath.org/2612.11418v2}{Hexagon 2612.11418v2}.

\bibitem{BA}
D. J. Barsky and M. Aizenman.
Percolation critical exponents under the triangle condition.
\emph{Ann. Probab.} \textbf{19} (1991), 1520--1536.

\bibitem{BK}
J. van den Berg and H. Kesten.
Inequalities with applications to percolation and reliability.
\emph{J. Appl. Probab.} \textbf{22} (1985), 556--569.

\bibitem{CZ}
Y. Chen and Y. Zhong.
The triangle condition for nearest-neighbour bond percolation above
six dimensions. Preprint, 29 December 2026.
\href{https://github.com/ChenDuan01/percolation-triangle-condition/tree/f7c30496f1f0397aa07cda7716476938a3d89fc6}{Manuscript and verification materials}.

\bibitem{DP}
H. Duminil-Copin and R. Panis.
An alternative approach for the mean-field behaviour of spread-out
Bernoulli percolation in dimensions $d>6$.
Preprint, \href{https://arxiv.org/abs/2410.03647v2}{arXiv:2410.03647v2} (2025).

\bibitem{DT}
H. Duminil-Copin and V. Tassion.
A new proof of the sharpness of the phase transition for Bernoulli
percolation and the Ising model.
\emph{Comm. Math. Phys.} \textbf{343} (2016), 725--745.

\bibitem{FH}
R. Fitzner and R. van der Hofstad.
Mean-field behavior for nearest-neighbor percolation in $d>10$.
\emph{Electron. J. Probab.} \textbf{22} (2017), paper 43, 1--65.

\bibitem{Graham}
P. Graham.
The triangle condition for nearest-neighbor bond percolation in ten
dimensions. Preprint, 16 December 2026.
\url{https://hexagonmath.org/pdf/2612.03135v1}.

\bibitem{HS}
T. Hara and G. Slade.
Mean-field critical behaviour for percolation in high dimensions.
\emph{Comm. Math. Phys.} \textbf{128} (1990), 333--391.

\bibitem{Harris}
T. E. Harris.
A lower bound for the critical probability in a certain percolation process.
\emph{Proc. Cambridge Philos. Soc.} \textbf{56} (1960), 13--20.

\bibitem{Hutch}
T. Hutchcroft.
On the derivation of mean-field percolation critical exponents from
the triangle condition.
\emph{J. Stat. Phys.} \textbf{189} (2022), article 6.

\bibitem{Qiu}
Z. Qiu.
The triangle condition for nearest-neighbour percolation in dimensions
nine and ten. A quantitative subcritical criterion and its applications.
Preprint, 17 December 2026.
\href{https://github.com/whyihaveyou/percolation-triangle-condition-d9-d10}{Manuscript and verification materials}.
\href{https://doi.org/10.5281/zenodo.25329709}{doi:10.5281/zenodo.25329709}.

\end{thebibliography}
\end{document}